\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Brown measure and spectral convergence for polynomials in independent random permutations}}
\title[Spectra of random permutations]{Brown measure and spectral convergence for polynomials in independent random permutations}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For every square matrix polynomial in independent uniform permutation matrices, with arbitrary complex coefficients and positive words, the empirical eigenvalue law converges in probability to Brown measure at free Haar unitaries. Off the constants the spectra converge in Hausdorff distance to the free spectrum. Both limits allow repeated letters and arbitrary coefficient ranks. They extend to scalar positive polynomials with added inverse letters, and to matrix coefficients satisfying a compression test.

An independent permutation in each coordinate also allows an arbitrary Laurent polynomial background. We treat rational feedback, classify the obstruction at a fixed parameter and compute both limiting spectral radii for a diagonal of fresh generators times a group matrix. Brown support equals spectrum for every bounded rational matrix over a virtually free group, including intermediate Moore--Penrose inverses.
\end{abstract}
\maketitle
A transposition changes a pencil by a matrix of bounded rank. For a block of size $r$ the unknown diagonal response has $r^2$ entries. We use $r^2+1$ tests with a common endpoint. With a fresh permutation in each coordinate a different obstruction appears, given by a bilinear form.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{Positive words and matrix coefficients} & \pageref{part:unitI}\\
II. & \hyperref[part:37]{Unperturbed permutations and the bilinear obstruction} & \pageref{part:37}\\
III. & \hyperref[part:39]{Curvature of the potential and the full spectrum} & \pageref{part:39}\\
IV. & \hyperref[part:38]{Independent phases, finite quotients and spectral radii} & \pageref{part:38}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Positive words and matrix coefficients}{unitI}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{I:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{I:#1}, \hyperref[I:proof:#1]{proof on p.~\pageref*{I:proof:#1}}}

\section{The eigenvalue law}\label{I:sec1}
Let $P_1,\ldots,P_b$ be independent uniform permutation matrices of order $N$, and let $u_1,\ldots,u_b$ be the corresponding generators in the free group von Neumann algebra with canonical trace $\tau$. For $d$ by $d$ matrices put $\Tr_\tau=\Tr\otimes\tau$ and $\ell(T)=\Tr_\tau\log|T|$. Brown measure $\mu_T$ has logarithmic potential $\ell(zI-T)/d$. Use algebraic multiplicity for finite eigenvalues.

\begin{maintheorem}\label{I:law}
For every $A\in M_d(\C\langle X_1,\ldots,X_b\rangle)$,
\[
 \frac1{dN}\sum_{\lambda\in\spec A(P)}\delta_\lambda
 \ \longrightarrow\ \mu_{A(u)},\qquad
 \spec\big(A(P)|_{\C^d\otimes\mathbf1^\perp}\big)
 \ \longrightarrow\ \spec A(u)=\supp\mu_{A(u)}
\]
in probability, weakly and in Hausdorff distance respectively. In particular the outer and inner spectral radii on this subspace converge. Any free basis is allowed.
\end{maintheorem}

\setcounter{tocdepth}{1}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Subject & Result and proof\\\midrule
Spectral convergence & Theorem~\go{law} and the Laurent case in Theorem~\go{positivepencil}.\\
Inverse letters & Corollary~\go{affine} gives a test by successive compressions.\\
A fixed matrix & Theorem~\go{fixed}, with the form case on p.~\pageref{I:proof:formproof}.\\
Several responses & Lemma~\go{dense} gives algebraic nonconcentration.\\
A common endpoint & Proposition~\go{common} eliminates the diagonal block even with a small singular subspace.\\
Support & Theorem~\go{support} and the empty-interior criterion, Corollary~\go{afinite}.\\
Scalar type & A first-return test, Corollary~\go{cswitch}.\\
Rational expressions & Corollary~\go{rational}. Uniform limits and exact ranks, Theorems~\go{uniformfamily} and~\go{mp}.\\\bottomrule
\end{tabularx}
\end{center}

If a letter acts on an $r$-dimensional space, interchanging two of its images changes the pencil by rank $r$. A single switch sees the unknown $r$ by $r$ diagonal block of an inverse. Fixing $r^2+1$ first endpoints lets us eliminate that block.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \i in {1,...,5}{
 \pgfmathsetmacro{\sy}{3.5-.68*\i}
 \node[circle,draw=MidnightBlue,inner sep=2pt] (a\i) at (0,\sy) {$i_{\i}$};
 \draw[MidnightBlue] (a\i) -- (3,1.46);
 \node at (5.4,\sy) {$\det\big(D+C_{\i}-Z_{\i}\big)=0$};
}
\node[circle,draw=BrickRed,fill=white] at (3,1.46) {$j$};
\draw[black!35] (7.6,-.2)--(7.6,3.15);
\node[BrickRed] at (9.55,2.92) {Shared by all five};
\node at (9.55,2.15) {$D=\begin{pmatrix}a&b\\c&d\end{pmatrix}$};
\node[MidnightBlue] at (9.55,1.14) {Separate for each};
\node at (9.55,.51) {$Z_\nu=H_{i_\nu j}+H_{j i_\nu}$};
\end{tikzpicture}
\caption{Five switches in rank two, with invertible $B$. Write $H_{ij}=V_iB^{-1}U_j$, $D=H_{jj}$ and $C_\nu=H_{i_\nu i_\nu}-I$. Eliminating the four entries of $D$ forces a polynomial relation among the $Z_\nu$. With a border of size $k$ and retained corner rank $h$ the degree in each $Z_\nu$ is $r-k+h$.}\label{I:fig}
\end{figure}

A positive word uses no inverse letters. Constants are allowed. In the next criterion one may enlarge the pencil by identity blocks before making the change of variables.
\begin{maintheorem}\label{I:positivepencil}
Let $A$ be square over the complex free group algebra. Suppose that in some free basis there are $k\ge0$ and two matrices $U,V$ invertible over this algebra such that
\[
            M(z,X)=U(X)\big((zI-A(X))\oplus I_k\big)V(X)
\]
uses only positive words and $\det M(z,0)$ is not identically zero. Then both limits of Theorem~\ref{I:law} hold for $A$.
\end{maintheorem}
For example take arbitrary positive words $W_1,W_2$ and a positive-word matrix polynomial $F$ with $F(0)$ invertible. Multiplying the characteristic pencil on the left and right by the two words proves the hypothesis for
\[
                         W_1^{-1} F W_2^{-1}.
\]
This includes $P+P^{-1}+G(P,Q,\ldots)$ for any positive-word matrix polynomial $G$, with identity coefficients on the first two terms. It also includes $(PQ)^{-1}(I+QP)=Q^{-1}P^{-1}+Q^{-1}P^{-1}QP$. Its commutator term is nonidentity with zero abelianization, which prevents positivity in any basis.

\begin{corollary}\label{I:affine}
For arbitrary complex $c_i$ and every positive-word polynomial $F$, the two limits hold for
\[
                    F(P)+\sum_i c_i P_i^{-1}.
\]
For matrix $F$ they hold with arbitrary inverse coefficients $B_i$ whenever one $B_i$ is invertible, or whenever each is a complex multiple of a Hermitian matrix. More generally start with $V=W=\C^d$ and process the $B_i$ in any chosen order. At step $i$ replace $V,W$ simultaneously by
\[
     \ker(\operatorname{pr}_W B_i|_V),\qquad
     W\ominus \operatorname{pr}_W B_i V .
\]
It suffices that the final $\operatorname{pr}_W(zI-F(0))|_V$ be generically invertible, allowing both spaces to be zero.
\end{corollary}
\begin{proof}\pf{affine}
Write the old generators as $s_b=x_b$ and $s_i=s_{i+1} x_i s_{i+1}$ in a new free basis, taking the chosen order. These substitutions are invertible successively. For $j,h>i$ the words
\[
                    s_j^{-1}s_i,\quad s_i s_h^{-1},\quad
                    s_j^{-1}s_i s_h^{-1}
\]
are positive and nonempty after cancellation. Indeed each later $s_j$ is both a prefix and a suffix of $s_{i+1}$, and the central $x_i$ survives.

For example with two letters $s_2=x_2$ and $s_1=x_2x_1x_2$,
\[
 s_2^{-1}s_1=x_1x_2,\qquad s_1s_2^{-1}=x_2x_1,\qquad
 s_2^{-1}s_1s_2^{-1}=x_1 .
\]
In the unprocessed rows of the characteristic pencil keep all negative terms confined to the unprocessed columns. Initially this holds. At step $i$ use unitary row and column bases on the unprocessed spaces to isolate an invertible block of the compressed coefficient of $s_i^{-1}$ with zeros elsewhere. Multiply its rows on the left by $s_i$ and normalize the block to the identity. These pivot rows are now positive, with constant part supported exactly on the pivot columns. The only negative entries in the remaining rows and these columns are multiples of $s_j^{-1}$ with $j>i$. Subtract those multiples of the pivot rows. The nonconstant terms of the pivot rows start as $s_i$ times a positive word or as $s_i s_h^{-1}$ for $h>i$. By the three cancellations, the corrections beyond the targeted entries are positive with zero constant term. Thus the induction continues. The unprocessed constant block is always the indicated compression. The same is true of the remaining inverse coefficients on unprocessed columns.

All row and column operations are invertible over the group algebra and independent of $z$. The final constant matrix is block triangular with invertible diagonal blocks, generically in $z$. Theorem~\ref{I:positivepencil} applies. Process an invertible coefficient first if available. For multiples of Hermitian matrices $V=W$ throughout, and the final compression has leading coefficient the identity.
\end{proof}

Strong convergence off the constants is due to Bordenave and Collins \cite{bc}. It controls the resolvent outside the limiting spectrum. The eigenvalue problem inside that set depends on the logarithms of the smallest singular values. Parraud \cite[Theorems 1.1 and 1.2]{parraud} gives quantitative outlier bounds in the self-adjoint setting and a norm theorem for nonnegative coefficients. The step needed here is uniform integrability of the logarithm at zero. Transpositions and interpolation of expected traces also appear in the work of He and Huang \cite{hh} on regular digraphs.

Write $E=\bigoplus_{i=1}^b E_i$ for nonzero finite dimensional complex spaces with fixed orthonormal bases. On copies of $E$ at $N$ sites put
\[
 \Pi=\bigoplus_i(P_i\otimes I_{E_i}),\qquad B=\Pi-K,\qquad K=(K_{ij})\in\operatorname{End}E,
\]
where $K$ acts separately at each site. A subspace is graded if it is the sum of its intersections with the $E_i$. Call $K$ simple if its only graded invariant subspaces are zero and $E$. A weighted cycle has a homogeneous basis in which $K$ takes each vector to a nonzero multiple of its successor in one cyclic order. A type can occur several times in this order. Superscript $t$ denotes transpose without conjugation.

\begin{maintheorem}\label{I:fixed}
Let $K$ be simple, nonzero and not a weighted cycle. Suppose $I-K$ is invertible. If $K$ is invertible and $K$ and $K^{-t}$ are conjugate by an invertible block diagonal matrix, assume every type has even dimension. Then for some $C<\infty$,
\[
                     \Pr\{s_{\min}(B)\le N^{-C}\}\longrightarrow0.
\]
\end{maintheorem}
The conjugacy is equivalent to $K^tJK=J$ for an invertible block diagonal $J$. In this case one odd type forces singularity with probability at least $1/2$ by Lemma~\ref{I:parity}.

\section{Growth and entropy of the labels}\label{I:sec2}
Fix the assumptions of Theorem~\ref{I:fixed}. An input $x$ has labels $x_i(v)\in E_i$ and matched outputs $w=\Pi x$. We also allow a fixed number of columns at once, with $K$ acting on each. At a uniform site we study the joint distribution of these labels, even when the arrays depend on all the permutations.

\begin{lemma}\label{I:branch}
Every nonzero vector supported on a single type has nonzero images along at least $m$ distinct paths of length $l(m)$, for some finite $l(m)$ independent of the vector. Here a path uses one block of $K$ at each step. The same holds for $K^t$.
\end{lemma}
\begin{proof}\pf{branch}
Every block column is injective as a map into $E$, by simplicity and the exclusion of the zero case. An infinite orbit of a nonzero vector staying in one type at each step spans $E$, as does every tail, by graded invariance. Thus $K$ would be invertible. For each infinite type itinerary take the space of vectors following it, including zero. These spaces for distinct itineraries are in direct sum. In any finite relation project at the first index distinguishing the itineraries, after applying the corresponding power of $K$, then pull back by invertibility and repeat. Only finitely many itineraries can occur. A periodic tail gives an eigenvector of the return power on its itinerary space, with nonzero eigenvalue. The successive vectors up to the least period are independent by the distinct itineraries and span a graded invariant subspace. This gives the excluded cycle. Compactness on the type unit spheres now gives a uniform depth with two surviving paths, and iteration suffices. Transposition preserves simplicity by annihilators and preserves the cycle alternative.
\end{proof}

For a fixed bounded number of exceptional sites independent of the matching, allow arbitrary errors there. The exceptional sets in the forward and transposed problems need only be separately independent of the matching.

\begin{lemma}\label{I:growth}
There exist $c,\delta,\eta>0$ and $L>1$ such that with probability tending to one, simultaneously for all arrays and thresholds $a>0$, the following holds. Put $E_a(x)=\{(i,v):\|x_i(v)\|\ge a\}$. If $\|Bx(v)\|\le ca$ off the exceptions and $1\le k=|E_a(x)|\le\delta N$, then $|E_{a/L}(x)|\ge(1+\eta)k$. This holds also for the transpose.
\end{lemma}
\begin{proof}\pf{growth}
The $k$ matched pairs give $2k$ ends. For each fixed small $\epsilon>0$ they occupy at least $(1-\epsilon)k$ ordinary sites with high probability uniformly in the selection, for sufficiently small $\delta$. Indeed choose $s$ ordinary sites, then subsets of their bounded lists of ends and of the exceptional lists. Matching prescribed sets costs $\prod_i\binom N{k_i}^{-1}\le(k/N)^k$ for type counts $k_i$. If $e$ is the number of exceptional sites, the union bound is
\[
 \sum_{s=0}^{\lfloor(1-\epsilon)k\rfloor}\binom Ns 2^{2b(s+e)}
              (k/N)^k\le \big(C(k/N)^\epsilon\big)^k .
\]
Choose $\delta$ so that $C\delta^\epsilon<1/2$. Each term for fixed $k$ tends
to zero and $2^{-k}$ dominates the sum.

If fewer than $\eta k$ new pairs enter, discard also sites meeting any new end. Elsewhere a singleton is impossible by injectivity of each block column and the equation, and two outputs alone are impossible for small $c+1/L$. Write $G$ for the remaining occupied ordinary sites and $d_v$ for the number of old ends there. Then
\[
 |G|\ge(1-\epsilon-2\eta)k,\quad d_v\ge2,\quad
 (2k-\sum_{v\in G}d_v)+\sum_{v\in G}(d_v-2)
 \le 2(\epsilon+2\eta)k.
\]
This bounds both the discarded ends and the ends at sites of degree at least three, since $d\le3(d-2)$ for $d\ge3$. Equality of total input and output counts leaves only $O((\epsilon+\eta)k)$ ends in two-input sites. At the others one input gives one output under $K$ up to error $O((c+1/L)a)$. Following the matching, any prescribed fixed length of consecutive such steps occurs for small enough $\epsilon,\eta$, since each bad end spoils only boundedly many starting points. Divide by the starting norm at least $a$. For the two-path length in Lemma~\ref{I:branch} this contradicts compactness as $c+1/L$ tends to zero. The same proof applies to $K^t$ and inverse permutations.
\end{proof}

Choose $\beta>0$ with $L^\beta<1+\eta$ and put
\[
       q(x)=\max_{a>0}a(|E_a(x)|/N)^{1/\beta}.
\]
This homogeneous functional is continuous by order statistics, with
\[
 b^{-1/2} N^{-1/2-1/\beta}\|x\|_2\le q(x)\le b^{1/\beta}\|x\|_2.
\]
If $q(x)=1$ and errors off exceptions are $o(1)$, a maximizing $a$ is at least $b^{-1/\beta}$ and $|E_a|>\delta N$. The empirical distributions are tight by the tail $R^{-\beta}$ and every limit is nonzero. On a fixed-dimensional space choose a basis maximizing absolute determinant in any coordinates among columns with $q\le1$. Replacing one column shows
\[
     \max_j|c_j|\le q\left(\sum_j c_jx_j\right)\le C\max_j|c_j|
\]
since replacing column $j$ multiplies the determinant by $c_j$, while
\[
 E_a\left(\sum_{j=1}^l c_jx_j\right)
 \subset\bigcup_{j=1}^l E_{a/(l\max|c_j|)}(x_j).
\]
Thus every nonzero fixed column combination survives in every limit when the errors after normalization vanish. Both coordinate changes have polynomial norm whenever the original column map has polynomial norm and polynomially bounded inverse on its image.

\subsection{Conditional product laws}
Use lower-case letters for the limiting labels at a uniform site as well. A pair of arrays has matching
\[
              (x,v)\longmapsto(w,y),\qquad
              w=Kx,\qquad v=K^t y
\]
in the limit. The equations at finite $N$ may have errors tending to zero outside the bounded exceptional sets. In particular $(x_i,v_i)$ and $(w_i,y_i)$ have the same law. Assume a common power tail as above, allowing fixed multiplicative constants.

\begin{lemma}\label{I:entropy}
On events with probability tending to one the following assertions hold for every such subsequential empirical limit.
\begin{enumerate}
\item The law of $x$ is absolutely continuous relative to the product of its type marginals. The same holds for $y$. When all input types are countably supported their labels are independent.
\item Given $x$, the law of $y$ is almost surely absolutely continuous relative to $\bigotimes_i\mathcal L(y_i\mid w_i)$. Interchanging the two systems gives the reverse assertion.
\item For any finite symbols on matched labels, if all output symbols are determined by the input symbols at a site in the limit, the input symbols are independent across types. One may reverse the matching.
\end{enumerate}
\end{lemma}
\begin{proof}\pf{entropy}
For a fixed finite alphabet and joint site histogram of the two lists of symbols, the expected number of realizations is the multinomial count of site assignments times
$\prod_i((\prod_a(Np_i(a))!)/N!)$ for matched type marginals $p_i$. For the count $Z_\nu$ at histogram $\nu$ on a fixed alphabet $\mathcal A$ this reads
\[
 \E Z_\nu
 =\frac{N!}{\prod_{\xi\in\mathcal A}(N\nu_\xi)!}
    \prod_i\frac{\prod_a(Np_i(a))!}{N!}
 =\exp\{N[H(\nu)-\sum_iH(p_i)]+O_{\mathcal A}(\log N)\}.
\]
Incompatible marginals give zero. There are at most $(N+1)^{|\mathcal A|}$ histograms. Markov's inequality gives
\[
             H(\text{both lists})\ge\sum_i H(p_i)-o(1)
\]
simultaneously for all realized histograms. Diagonalize over alphabet sizes. The inequality passes to continuity partitions in the limit. Finite measurable symbols follow by approximation in probability with the same tests on matched ends, proving part 3.

Use nested translated grids with null boundaries, first truncated to finite alphabets. Each full grid has finite entropy by the power tail, using dyadic annuli. Thus the inequality passes by increasing the truncation. At mesh $\rho$ the conditional cell entropy of $w$ given the cells of $x$ is bounded independently of mesh since a linear image of a cell meets a bounded number of cells. Hence $\sum_i H(x_{i,\rho})-H(x_\rho)$ is bounded, giving part 1 by refinement and monotone convergence of relative entropy. If the output is countably supported, finitely many points carry probability $1-\epsilon$ and at most one of them is possible per input cell tuple at fine mesh. The conditional cost is at most binary entropy plus $O(\epsilon)$, which gives independence.

Use mesh $\delta$ on $x,w$ and $\rho$ on $y,v$, and set $X=x_\delta,W=w_\delta,Y=y_\rho,V=v_\rho$.
The matched edges identify the entropies of $(X_i,V_i)$ and $(W_i,Y_i)$.
Consequently
\begin{align*}
 \sum_i H(W_i)+\sum_iH(Y_i\mid W_i)
 &\le H(X,W)+H(Y\mid X,W)+H(V\mid X,W,Y)\\
 &\le H(X)+H(Y\mid X,W)+C .
\end{align*}
Here $H(X)\le\sum_i H(X_i)=\sum_i H(W_i)$. Refine $\delta$ first.
Finite cell entropy and martingale convergence give
\[
 \int D_{\rm KL}\left(\mathcal L(Y\mid x)\,\middle\|\,
              \bigotimes_i\mathcal L(Y_i\mid w_i)\right)d\mathbb P(x)
 =\sum_i H(Y_i\mid w_i)-H(Y\mid x)\le C .
\]
The relative entropies increase under refinement of $\rho$, proving part 2.
\end{proof}

\section{Random subspaces and return paths}\label{I:sec3}
The differentials of a polynomial relation at a random label span a random subspace. Two return paths will force this subspace to contain a deterministic direction. In extracting the empirical limit include the labels at every fixed translate of the root by words in the permutations. Tightness on finite lists suffices by diagonal extraction. This gives an invariant probability on labelled rooted configurations. We work on the high probability events of strong convergence in \cite[Theorem 3]{bc}, using diagonal extraction on a countable dense set of tests.

\begin{lemma}\label{I:compact}
For two noncommuting words $g,h$ the shift action on the limiting field has no nonzero finite dimensional invariant subspace in mean-zero $L^2$. In particular a random subspace in a fixed complex vector space transported by two fixed invertible maps under these shifts is constant almost surely.
\end{lemma}
\begin{proof}\pf{compact}
For bounded continuous functions on finitely many labels, centre the corresponding functions on the finite sites. Their norms and translated inner products converge. Thus every matrix polynomial in shifts on mean-zero $L^2$ has norm bounded by the free norm, first on these functions and then by density. Matrix sizes and coefficients may be fixed after taking the limit by continuity. The two words freely generate a free subgroup of rank two, by the subgroup theorem and Hopficity of finitely generated free groups. If a nonzero finite dimensional unitary representation occurred, tensor with its conjugate and average the two generators and their inverses. There is an invariant vector, whereas the free norm is at most $\sqrt3/2$. Indeed on each subgroup orbit diagonal unitary conjugation removes the matrix weights, and orienting the tree towards an end gives the adjacency bound $2\sqrt3$ by Cauchy--Schwarz.

Dimension of the random subspace is invariant and hence constant. Embed the Grassmannian by exterior powers in projective space. Its distribution is invariant under the group of the two induced projective maps. Take the least projective dimension of a subspace of positive measure. Distinct translates have null intersection, hence the orbit is finite. Indicators of this orbit after centring must all vanish, so one projective subspace has full measure and every proper subspace of it has measure zero. On that subspace the acting projective group has compact closure. Indeed normalize representing matrices to norm one and pass to a limit. A singular limit would push almost every line into its proper image, contrary to invariance and bounded convergence. The compact group preserves a Hermitian form after lifting by representatives of determinant modulus one and averaging. Entries of the orthogonal projection onto the random line now span a finite dimensional invariant space. Subtracting their means proves constancy.
\end{proof}

A path in the block matrix $M$ has product $M_{i_l i_{l-1}}\cdots M_{i_1 i_0}$. In the next lemma the shift to accompany a step is the generator of the arriving type, or consistently its inverse. The same argument works with the departing type by moving the label to the opposite matched end.

\begin{lemma}\label{I:transport}
Let $M$ be a direct sum of finitely many simple nonzero systems on the same types,
none a weighted cycle. For random subspaces satisfying
\[
 M_{ij}D_j(\omega)\subset D_i(g_i\omega)
\]
almost surely, with shifts as above, a nonzero subspace with positive probability
implies that some $D_i$ contains a fixed nonzero vector almost surely.
For copies of a single system the spaces then contain all type vectors in a common fixed multiplicity direction.
\end{lemma}
\begin{proof}\pf{transport}
Discard summands on which all $D_i$ have a.s. zero projection.
Choose a path product $A$ of least positive rank on the remaining sum,
with image $W$ at type $i$. In a summand with $A\ne0$, paths from any nonzero
input span all type spaces by simplicity. Thus for some prefix $P$ and some $j$,
$\Pr(APD_j\ne0)>0$ by countability. Transport gives $\Pr(D_i\cap W\ne0)>0$.

Choose a vector of $W$ with nonzero component in that summand.
By Lemma~\ref{I:branch} two distinct paths of equal length survive on this component.
Extend both by spanning so that a final $A$ leaves a nonzero image.
For the resulting return products $R_1,R_2$, minimality gives
\[
 0<\rank(R_\nu A)=\rank A,\qquad R_\nu W=W .
\]
Their shift words disagree in a fixed initial segment in traversal order.
For departing labels retain one extra step to record the last differing type.
Commuting positive words are powers of a single word, so these shifts do not commute.

Under each return $D_i\cap W$ is transported by inclusion. Its dimension has unchanged expectation, so inclusion is equality a.s. Lemma~\ref{I:compact} makes the intersection deterministic.
The deterministic vectors lying in each $D_i$ almost surely form a graded invariant family. For repeated copies of one system, Burnside's theorem gives all matrix units on the simple factor. Applying them to any nonzero vector gives the last assertion.
\end{proof}

\subsection{Gradients at a random point}
For a finite-dimensional complex random vector $Z$ and an integer $d$ let $\nu_d(Z)$ list its holomorphic monomials through degree $d$, including $1$. Partition its law up to null sets by linear subspaces of the monomial space. At each dimension in increasing order take all subspaces of that dimension of positive remaining mass and remove their union. The list at each step is countable since distinct members intersect in sets of remaining mass zero. At a typical point let $L_Z$ be its assigned subspace. For each fixed subspace $F$ one has
\[
                \nu_d(Z)\in F\quad\Longrightarrow\quad L_Z\subset F
                 \qquad\text{almost surely}.
\]
Indeed a proper intersection at the assigned stage has remaining mass zero.

Let $D_d(Z)$ be the span at $Z$ of differentials of polynomials whose coefficient functionals annihilate $L_Z$. Each fixed polynomial of degree at most $d$ vanishing at $Z$ has differential in this span almost surely on its zero event. If a nonzero polynomial has positive zero probability, some such span is nonzero with positive probability. Take a partial derivative of one order less than the first nonzero derivative at a zero, using the finite list of choices. Conversely, for any fixed functional $h$, on the event $h\in D_d(Z)$ the scalar $hZ$ takes only countably many values up to a null set. For each assigned subspace take a basis of annihilating polynomials. The locus where these vanish and their differentials span a space containing $h$ is real semialgebraic by the rank test. Each of its finitely many components is connected by piecewise smooth paths, along which $hZ$ is constant by differentiation.

The same construction works measurably for a conditional law. To see this, list the atoms of the distributions of spans of $1,\ldots,\dim\nu_d$ independent monomial samples from that law. Each assigned subspace occurs since independent draws in its remaining part span it with positive probability. Atomic spans have positive mass for the monomial law, as the first sample lies in the span. Taking a listed subspace of minimum dimension containing the point thus gives the same assignment almost surely by the fixed-subspace property applied to the list. Atoms of a probability kernel on a standard Borel space can be listed by embedding it in $[0,1]$, using rational quantiles and testing for a positive jump. Bases and spans are measurable by elimination. We write $D_d(Z\mid W)$ for the resulting space.

\begin{lemma}\label{I:dense}
Suppose $K$ is simple, nonzero, not a weighted cycle, and $I-K$ is invertible. For a joint assertion also assume that if $K$ is invertible it is inequivalent to $K^{-t}$ under typewise similarity. In any limiting field in which every nonzero column combination survives, every nonzero complex polynomial in the entries of $(w_i,y_i)$ has zero probability of vanishing, at each type $i$. The same holds for $(x_i,v_i)$ and for frames on just one side.
\end{lemma}
\begin{proof}\pf{dense}
First consider $x$ alone. If a basis polynomial for the assigned subspace of $w_i$ vanishes at $\sum_jK_{ij}x_j$, hold all inputs except $x_j$ fixed. Under the product law the differential in this variable lies in $D_d(x_j)$ almost surely on the zero event. By Fubini, countability of the basis lists and absolute continuity we obtain
\[
                 K_{ij}^t D_d(w_i)\subset D_d(x_j)
\]
with the transpose acting column by column. On matched sites the assignments agree. Lemma~\ref{I:transport} applies along reversed paths with shifts by inverse source letters. A positive probability of a polynomial zero would give a fixed nonzero functional with countable law.

The functionals with countable laws are linear subspaces and form an invariant family for the transpose. Indeed for a sum with countable law, every summand takes values among the atoms of its marginal almost surely. This follows by fixing the other variables under the product comparison. The algebra generated by $K^t$ and the type projections is the full matrix algebra by Burnside's theorem. Matrix units now show that some fixed nonzero column combination has countable law as a vector at every type. This argument works also for $\operatorname{diag}(K,K^{-t})$ in the invertible case. Its two simple systems are inequivalent by hypothesis. The generated algebra before column repetition is the product of the two full matrix algebras. Indeed it projects onto both, and the image of one projection kernel in the other factor is an ideal. A zero image would give an isomorphism of matrix algebras identifying all generators, hence a simultaneous similarity preserving the types. Thus one can isolate a combination in a single system.

Write $A$ for that simple system and $Z_i$ for the selected combination at input $i$. Its type laws are independent at a site by the countable case of entropy, so
\[
                 Z_i\ \stackrel{\rm law}{=}\ \sum_j A_{ij}Z_j
\]
with independent variables on the right. Deterministic laws give zero since $I-A$ is invertible, contrary to normalization. Otherwise the spans of differences of atoms are full at every type, since independence makes these spans an invariant family. Choose finite affinely spanning sets of atoms. Every nonzero scalar projection has two distinct atoms of mass at least a common $\epsilon>0$. Iterate the identity using fresh independent copies down the tree. In a fixed nonzero scalar projection the number of nonzero terms grows exponentially by Lemma~\ref{I:branch} for the transpose. Each term can independently be made a fair two-point choice with probability $2\epsilon$ by splitting off these masses. Given the chosen terms and the other summands, project onto a real line separating each pair and order its values. For $m$ nonzero terms let $Q\sim\operatorname{Bin}(m,2\epsilon)$ count the fair choices. A level set is an antichain. Counting maximal chains gives, for the fixed projection $h$,
\[
 \sup_z\Pr(hZ_i=z)\le
 \E\left[2^{-Q}\binom Q{\lfloor Q/2\rfloor}\right]
 \le C\,\E(1+Q)^{-1/2}\longrightarrow0 .
\]
This contradicts countable support.

This proves the assertion for $x$ and, on reversing the matchings, for $y$. When $K$ is invertible the joint argument applies to $(x,v)$ since $y=K^{-t}v$. Nonzero combinations of the $v$ columns survive since matching preserves their functional $q$.

Suppose now that $K$ is singular. Use $D_d(v_i\mid x_i)$ and $D_d(y_j\mid w_j)$. Conditional on the full $x$, the lists for all of these laws are fixed, and the conditional product comparison allows variation of one $y_j$ at a time. Differentiating $v_i=\sum_j K_{ji}^t y_j$ as above gives
\[
               K_{ji}D_d(v_i\mid x_i)\subset D_d(y_j\mid w_j).
\]
A nonzero space with positive probability would give a fixed nonzero direction almost surely by Lemma~\ref{I:transport}. Its scalar law is conditionally countable. Directions whose scalar laws are countably supported almost surely given their corresponding input form an invariant family for $K$. Indeed given $x$ each summand of the conditionally countable sum must belong to the atom list of its own law given $w_j$ by the same product comparison. These lists are countable and measurable. The matrix unit argument gives a fixed nonzero column combination, denoted by $V_i$ at type $i$ of $v$, with countable law given $x_i$ for every $i$.

Choose $0\ne a\in\ker K$. Then $\sum_i a_i^t V_i=0$. Pick $i$ with $a_i\ne0$. For every fixed scalar $c$ the probability that $c$ belongs to the conditional atom list of $a_i^t V_i$ given $x_i$ is zero, since its unconditional law is atomless by the one-sided conclusion for $y$. Fixing the other inputs under the product of the $x_j$ laws gives only countably many targets from their atom lists. The displayed relation therefore has probability zero by absolute continuity of the input law. This contradiction proves that all conditional differential spaces vanish. For almost every conditioning point the construction at all degrees now excludes positive mass on any proper polynomial zero set. The null set can be chosen independently of the polynomial since the countably many events $D_d\ne0$ suffice. Since the marginal $x_i$ has the same property, specializing the coefficients of a joint polynomial proves the result.
\end{proof}

\begin{corollary}\label{I:flats}
For each list separately, every proper affine subspace in a type has mass zero.
For singular $K$ this holds also for $\mathcal L(y_i\mid w_i)$ and $\mathcal L(x_i\mid v_i)$ almost surely.
\end{corollary}
\begin{proof}\pf{flats}
Apply the degree-one assertion of Lemma~\ref{I:dense} to the two lists separately.
For the conditional assertions use the vanishing of the conditional differential spaces in that proof and repeat with $K^t$ and the inverse matching.
\end{proof}

\section{Switches with a common endpoint}\label{I:sec4}\label{I:switch}
In this section assume $K$ singular or not graded conjugate to $K^{-t}$ whenever both lists occur in \eqref{I:small}. A polynomial bound means at most $N^C$ with fixed finite $C$, and a polynomial lower bound means at least $N^{-C}$. All block sizes and numbers of probes are fixed. We work on the simultaneous events above, including the growth event for each independently prescribed exceptional set in use. In particular, if $Z$ is a fixed list of forward and transpose columns with polynomial upper and lower singular bounds separately, satisfying their equations exactly away from the exceptions, then for any fixed degree $s$,
\begin{equation}\label{I:small}
  \sup_{\deg p\le s,\ \|p\|_{\rm coeff}=1}
       N^{-1}\#\{j:|p((\Pi Z_{\rm f})(j), Z_{\rm t}(j))|\le N^{-C_s}\}=o(1).
\end{equation}
Here evaluation keeps just one fixed type and $\|\cdot\|_{\rm coeff}$ is the Euclidean coefficient norm. Indeed make the maximizing basis changes after Lemma~\ref{I:growth}. The resulting substitution on polynomials of bounded degree and its inverse have polynomial bounds. After renormalization any violating sequence has a converging subsequence of unit polynomials and tight empirical laws. Uniform convergence on compact sets and Lemma~\ref{I:dense} exclude positive limiting mass at zero. The same proof permits errors off the exceptions tending to zero after the basis changes.

Fix a type of dimension $r$. Write $U_i$ for injection at site $i$ of its $r$ coordinates, and $V_i=U_i^t\Pi$. Transposing two images replaces $B$ by
\[
        B_{ij}=B-(U_i-U_j)(V_i-V_j).
\]
Choose $k<r$ and fixed isometric coordinate columns $U_*$ and coordinate rows $V_*$ of size $k$ in the two ambient spaces. Suppose the following inverse exists with polynomial norm:
\begin{equation}\label{I:border}
 \begin{pmatrix}B&U_*\\V_*&0\end{pmatrix}^{-1}
       =\begin{pmatrix}G&R\\ L&T\end{pmatrix}.
\end{equation}
We include $k=0$. The border may use a bounded list of independently sampled exceptional sites. Put
\[
                  H_{ij}=V_i G U_j,\qquad R_i=V_iR,\qquad L_i=LU_i.
\]
Block elimination gives the test matrix
\begin{equation}\label{I:test}
 Q_{ij}=
 \begin{pmatrix}
 T & L_i-L_j\\
 R_i-R_j & H_{ii}+H_{jj}-H_{ij}-H_{ji}-I_r
 \end{pmatrix}.
\end{equation}
In fact to solve $B_{ij}x=f$ introduce $u=(V_i-V_j)x$ and $v=V_*x$. Then $x=G(f+(U_i-U_j)u)+Rv$ and $Q_{ij}(v,u)^t=-(Lf,(V_i-V_j)Gf)^t$, using block column notation. Thus a polynomial lower bound for $|\det Q_{ij}|$ gives one for $s_{\min}(B_{ij})$.

\begin{proposition}\label{I:common}
Assume $K$ singular or not graded conjugate to $K^{-t}$. With the polynomial bound in \eqref{I:border} prescribed, for independent uniform distinct endpoints the probability that the bound holds and $s_{\min}(B_{ij})\le N^{-C}$ tends to zero for some fixed $C$.
\end{proposition}
\begin{proof}\pf{common}
Take $m=r^2+1$ independent uniform first endpoints $i_1,\ldots,i_m$. With probability tending to one they are distinct and the injected and extracted coordinates are disjoint from the corresponding border coordinates. On the event in \eqref{I:border} use the two lists
\[
     [R,\ GU_{i_1},\ldots,GU_{i_m}],\qquad
     [L^t,\ G^t V_{i_1}^t,\ldots,G^t V_{i_m}^t].
\]
They have polynomial upper bounds and constant lower singular bounds. Indeed for $x=Ra+\sum GU_{i_\nu}b_\nu$, applying $V_*$ recovers $a$ and projecting $Bx$ off the border columns recovers all $b_\nu$. The same proof transposes. Their residuals are supported only at the border and the first endpoints, using the matched preimages in the transpose case. The ordered list of those preimages is itself independent of the matching, since the first endpoints are independent uniform. Use fixed border coordinates or independent choices separate from the first endpoints, so that the two growth estimates apply separately.

At a uniform common endpoint $j$, estimate \eqref{I:small} therefore holds for the full list
\[
       t=(R_j,L_j),\qquad Z_\nu=H_{i_\nu j}+H_{j i_\nu}\quad(1\le\nu\le m).
\]
Indeed the two off-diagonal blocks before addition are separately among the observed coordinates up to transposition, and the displayed linear map is surjective. The block $D=H_{jj}$ is missing from the list. It occurs in all $m$ tests.

\subsection*{Elimination of the common diagonal} Write $F_\nu(t,Z_\nu,D)=\det Q_{i_\nu j}$ with the first-end data held fixed. Its degree in $Z_\nu$ is at most $r$, with terms of degree $r-k$ from using the two rectangular blocks in full. The degrees above $r-k$ require control when $T$ is nearly singular.

Treat $D$ as an additional matrix of $r^2$ indeterminates. For fixed $t,D$, translating $Z_\nu$ by the bottom diagonal block leaves the polynomial
\[
     \det\begin{pmatrix}T& L_{i_\nu}-L_j\\R_{i_\nu}-R_j&-Z_\nu\end{pmatrix}.
\]
The coefficient of a prescribed diagonal monomial of degree $r-k$ in this last polynomial is, up to sign, the product of the two complementary $k$-minors of the rectangular blocks. Its coefficient norm as a polynomial in $t$ is at least one. The difficulty of an arbitrarily small higher-degree coefficient can be handled by a finite choice of scales, as follows.

Choose a polynomial scale below which the nonzero singular values of $T$ will be discarded. More precisely, separate the singular values at two scales $N^{-a}>N^{-b}$ with none strictly between, and replace those at most $N^{-b}$ by zero to obtain $T_0$ of rank $h$. The retained singular values are at least $N^{-a}$. The resulting polynomials $F_\nu^0$ have degree $d=r-k+h\ge1$ in $Z_\nu$. Indeed at least $k-h$ rows and columns must be used across the two rectangular blocks. At degree $d$ the terms are independent of $D$ and the diagonal translations. The coefficient $c_\nu(t)$ of a prescribed diagonal monomial on $d$ coordinates has norm at least $cN^{-ah}$. Expanding in the remaining $k-h$ rows and columns, the highest degree terms in $t$ have as coefficients, up to signs, the $h$-minors of $T_0$. One has the claimed size by exterior powers. Equivalently, choose a monomial order graded first by $Z_\nu$ degree, then lexicographically with the diagonal variables first. The leading monomial $M_\nu$ on the first $d$ diagonal entries has this coefficient.

\subsection*{The dimension count}
Let $q$ denote the number of scalar entries of $(t,Z_1,\ldots,Z_m)$. Reduce every monomial of total degree at most $n$ in these $q$ variables by the $m$ equations over the rational function field of $t,D$, replacing $M_\nu$ by the negative of the other terms divided by $c_\nu(t)$. Give the $Z_\nu$ variables positive integer weights realizing graded lexicographic order on the finite list of terms to be compared. For example use successive powers of a base greater than the maximal degree for the lexicographic part, then add the same larger weight to every variable for total degree. The lists of variables are disjoint. A chain of replacements has length at most $n\max_i w_i$, since each step lowers the weight by at least one. Clear a common denominator $C(t)=(\prod_\nu c_\nu(t))^{C_0 n}$ for a fixed sufficiently large $C_0$. The resulting remainders have degree $O(n)$ in all variables and no term divisible by any $M_\nu$. In each group at least one chosen diagonal exponent vanishes. Choosing those $m$ exponents first bounds the number of surviving monomials by
\[
 d^m\binom{C n+q+r^2-m}{q+r^2-m}.
\]
Here $d\ge1$ since $k<r$. Thus for a fixed sufficiently large $n$ the cleared remainder map satisfies
\[
 \dim\operatorname{im}\le C n^{q+r^2-m}=C n^{q-1}
 < \binom{n+q}{q}=\dim\C[t,Z]_{\le n}.
\] A unit vector in the kernel of the remainder map gives
\begin{equation}\label{I:elim}
                 C(t)p(t,Z)=\sum_\nu A_\nu(t,Z,D)F_\nu^0(t,Z_\nu,D),
                 \qquad \|p\|_{\rm coeff}=1 .
\end{equation}
All degrees are bounded independently of $N$. After clearing denominators the multipliers have polynomially bounded coefficients, since the division uses only a bounded number of additions and multiplications of the original coefficients. In particular these upper bounds depend on the bound in \eqref{I:border} and are independent of $b$.

By \eqref{I:small}, outside a vanishing fraction of common endpoints, $|p|$ and every $|c_\nu|/\|c_\nu\|_{\rm coeff}$ have polynomial lower bounds. The left side of \eqref{I:elim} is therefore bounded below by $N^{-C_1(1+a)}$ for a fixed $C_1$. All evaluated variables have polynomial upper bounds from \eqref{I:border}. Reverting to $T$ costs $O(N^{C_2-b})$ on the right, with $C_2$ independent of $a,b$. Start at $a=1$ and choose the next exponent $b>C_2+C_1(1+a)+3$, iterating for $k+1$ consecutive intervals. At least one is empty of singular values in its interior. Use that interval, treating equality at its endpoints by the indicated convention. For $k=0$ simply use the empty block. Since the list is finite a single exponent suffices. Thus at least one of the $m$ switched matrices has a polynomial lower bound for its least singular value for all but a vanishing fraction of $j$.

Let $\mathcal B$ denote the border event and $p_j$ the fraction of first endpoints giving a failed switch at $j$, conditional on the original graph and border. By independent sampling and Jensen,
\[
 \Pr(\mathcal B,\ s_{\min}(B_{ij})\le N^{-C})^m
 \le \E[\mathbf1_{\mathcal B}p_j^m]+O(N^{-1})=o(1).
\]
The error allows repeated sites. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:fixed} without a preserved form]\pf{fixed}
Order singular values increasingly. First, if $s_r(B)\le N^{-a}$ for sufficiently large fixed $a$, take $r$ orthonormal right singular vectors $X$ for the first $r$ values. With high probability on this event $(V_i-V_j)X$ has a polynomial lower singular bound. Indeed condition on $i$ and use \eqref{I:small} at $j$ for the determinant of the difference. Its top coefficient has modulus one, and a large enough $a$ makes the normalized errors vanish by the bounds on $q$. Similarly if $s_1(B_{ij})\le N^{-a}$, a least left unit vector $y$ for the switched matrix has $\|y^*(U_i-U_j)\|$ polynomially bounded below, by transposition since the switched matching is uniform independently of the endpoints. The two events with both values at most $N^{-a}$ have vanishing joint probability, because
\[
     \|y^*(U_i-U_j)(V_i-V_j)X\|\le s_r(B)+s_1(B_{ij}).
\]
The lower bound exponents depend only on the normalization of orthonormal columns, so $a$ can be chosen larger than their sum.

Otherwise $s_r(B)>N^{-a}$. We explain the choice of the border for Proposition~\ref{I:common}. Use $r+1$ successive scales starting at $a$, each next exponent sufficiently large depending only on the preceding one and the fixed dimensions. Either $s_1>N^{-a}$, using the empty border, or for some $1\le k<r$ there is a separation
\[
                    s_{k+1}>N^{-a'},\qquad s_k\le N^{-b'}
\]
with consecutive exponents $a',b'$. Indeed the counts at or below the thresholds decrease weakly from at most $r-1$. Two consecutive counts must agree. A final count zero also permits the empty border at its scale.

Take $k$ coordinate probes on each side in the chosen type at independent uniform sites, one fixed internal coordinate per site. Sample both lists independently of the matching and the switch, before testing the border event. Their restrictions to the left and right bottom $k$-frames are invertible with polynomial bounds with high probability. To see this, use the maximizing bases of these frames. For a uniform site the observed row in $\C^k$ has every nonzero projection atomless by Lemma~\ref{I:flats}, provided the normalized errors vanish. Independent draws from any such limiting law give an invertible row matrix almost surely by successive conditioning. Hence the inverse bounds are polynomial by undoing the basis changes. Use the transpose with conjugated left frame, and use the input label for each system. The exponents here are independent of $a',b'$ once the errors vanish.

Set the first $k$ singular values to zero, obtaining $B_0$ with right and left kernel frames $X_0,Y_0$. To solve $B_0x+U_*u=f$, $V_*x=g$ use
\[
 u=(Y_0^* U_*)^{-1}Y_0^*f,\quad x_1=B_0^\dagger(f-U_*u),\quad
 x=x_1+X_0(V_*X_0)^{-1}(g-V_*x_1).
\]
Here $\|B_0^\dagger\|\le N^{a'}$. This gives inverse norm at most $N^{a'+C_3}$ for fixed $C_3$. Take $b'>a'+C_3+2$ and large enough for the normalized errors. A Neumann series restores the original matrix. Proposition~\ref{I:common}, with finitely many bounds, now excludes a smaller polynomial scale for the switched minimum. Since the switched matrix has the original law the theorem follows.
\end{proof}

\section{When a bilinear form is preserved}\label{I:sec5}\label{I:formsec}
We prove the remaining case of Theorem~\ref{I:fixed}. Suppose $K$ is graded conjugate to $K^{-t}$. There is a nonsingular block diagonal matrix $J$ with $K^tJK=J$. It is unique up to scalar by simplicity, since the ratio of two such matrices commutes with $K$ and the type projections. Thus $J^t=\sigma J$ with $\sigma=1$ or $-1$. Extend $J$ to all sites by repetition. The permutation block $\Pi$ preserves $J$.

\begin{lemma}\label{I:parity}
If some type has odd dimension, then $\Pr(B\text{ singular})\ge1/2$ for $N\ge2$. If all type dimensions are even, $\dim\ker B$ is even in the symmetric case.
\end{lemma}
\begin{proof}\pf{parity}
Let $O=K\Pi^{-1}$. Its eigenvalues counted with algebraic multiplicities are invariant under inversion. Hence absence of the eigenvalue one forces $\det O=(-1)^{N\dim E}$. An odd type makes its determinant sign uniform. When all types have even dimension, $\det\Pi=1$ and $\det K=1$ by invertibility of $I-K$, so the generalized one-eigenspace has even dimension. The form restricts nondegenerately there. Indeed the adjoint with respect to the form of $O-I$ is $O^{-1}-I$, invertible on all other generalized eigenspaces, so these spaces are orthogonal to the generalized one-eigenspace. In the symmetric case the Cayley transform $(I-O)(I+O)^{-1}$ there is skew-adjoint for the form, hence has even rank. Its nullity is $\dim\ker B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:fixed} in the case of a preserved form]\pf{formproof}
All types now have even dimension. Fix one of dimension $r$ and use output coordinates $Y=\Pi x$. Put
\[
          A=I-K\Pi^{-1},\qquad E_c=I-A/2,\qquad \eta=-\sigma.
\]
The identity $O^tJO=J$ becomes
\begin{equation}\label{I:mid}
               (AY)^tJ E_cY'+(E_cY)^tJ AY'=0 .
\end{equation}
The switch has matrix $A-DD^t$ in these coordinates, with $D=U_i-U_j$. The argument with $r$ small singular values in the preceding proof uses the forward and transpose lists separately, so it applies unchanged. The same holds for the choice of scales $a',b'$ with $k<r$ small singular values, since right multiplication by $\Pi^{-1}$ preserves singular values. We can make $b'$ arbitrarily large as a function of $a'$ when setting up these finitely many scales.

\subsection*{The border at the midpoint}
Choose $k$ columns $U_*$ at independent uniform sites in the chosen type, one fixed coordinate per site. Solve
\begin{equation}\label{I:midborder}
       AY+U_*a=f,\qquad U_*^t J E_cY=v,\qquad
       Y=G f+R v,\quad a=L f+T v .
\end{equation}
With high probability on the scale event this system has inverse of norm at most $N^{a'+C_0}$ and $\|T\|\le N^{2a'+2C_0-b'}$ for a fixed $C_0$. For $k=0$ take the ordinary inverse. Otherwise let $X$ have orthonormal columns spanning the bottom right singular space of $A$. The matrix $U_*^t J X$ has a polynomial lower singular bound by the forward estimate on $\Pi x$ and independent sampling, as in the preceding proof. The same holds for $U_*^t J E_c X$ since $\|AX\|\le N^{-b'}$. Furthermore
\[
                   A^t J X=-J O^{-1} AX
\]
has norm $O(N^{-b'})$. Thus $J X$ is within $O(N^{a'-b'})$ of the conjugate bottom left space, and the projected columns are uniformly well conditioned. Transposition gives the required lower bound for the restriction of $U_*$ to the left frame. Set the bottom $k$ singular values of $A$ to zero in the first equation, keeping the second row fixed. The elementary border inversion in the preceding proof gives inverse norm $N^{a'+O(1)}$ and bottom right corner zero. Restoring $A$ by a Neumann series proves the bounds. All fixed exponents here come from the frame estimates, independently of $b'$ once the errors vanish.

\subsection*{The switch test}
Insert $f=Du$ in \eqref{I:midborder}. The test on $(v,u)$ has output
\[
                 (-\sigma a,\ D^t J E_cY).
\]
A polynomial bound on its inverse gives one for $(A-DD^t)^{-1}$. Indeed to solve with right side $g$ replace $f$ by $Du+g$ and prescribe $a=0$, $D^t J E_cY=-D^t J g/2$. Since $D^tJ=J_i D^t$ with $J_i$ the form on the chosen type and $D^tD=2I$, these equations give $D^tY=u$. All right sides and maps have polynomial bounds.

In matrix form this test is
\[
 Q=\begin{pmatrix}-\sigma T&-\sigma LD\\
 D^t J E_cR&D^t J E_cGD\end{pmatrix},\qquad Q^t=\eta Q .
\] In detail, substituting two data sets gives
\[
    u^t D^tJ E_cY' - a^t v'
              +\sigma (u')^tD^tJ E_cY-\sigma v^t a'=0.
\]
Also $(J E_c G)^t=\eta J E_c G$ by using arbitrary sources and $v=v'=0$. In the symmetric-form case the corner $-\sigma T$ is skew-symmetric and $\dim\ker T=\dim\ker A$, since \eqref{I:midborder} with $f=0$, $a=0$ identifies the kernels. Thus $k$ is even by Lemma~\ref{I:parity}.

Set $T$ to zero in $Q$ provisionally. With $H_{ij}=U_i^t J E_c G U_j$ and $R_i=U_i^t J E_c R$, the resulting test is
\begin{equation}\label{I:structured}
    Q^0=\begin{pmatrix}
      0&\eta(R_i-R_j)^t\\
      R_i-R_j&H_{ii}+H_{jj}-H_{ji}-\eta H_{ji}^t
    \end{pmatrix}.
\end{equation}
Take $m=r^2+1$ first endpoints as before. At a common endpoint $j$ the full list of $R_j$ and $H_{j i_\nu}$ satisfies \eqref{I:small} in the forward system alone. Indeed use the columns $R,GU_{i_1},\ldots,GU_{i_m}$ as output coordinates. The second border equation recovers coefficients on $R$ and the first recovers the remaining ones by projection off $U_*$. Away from the exceptional sites $E_cY=Y$ for these columns. The equation in input coordinates has residual supported at the independent exceptional sites. Left multiplication by the type form is invertible. Thus the separate variables
\[
                   Z_\nu=H_{j i_\nu}+\eta H_{j i_\nu}^t
\]
have the same estimate jointly with $R_j$ in independent coordinates of their symmetry class, by surjectivity of symmetrization.

\subsection*{The leading terms}
Each determinant in \eqref{I:structured} has degree $d=r-k>0$ in $Z_\nu$. For $\eta=1$ use the monomial in the first $d$ diagonal variables. For $\eta=-1$ both $r,k$ are even. Use the monomial
\[
                 Z_{12}^2 Z_{34}^2\cdots Z_{d-1,d}^2 .
\]
In either case the coefficient up to sign is the square of the minor of $R_{i_\nu}-R_j$ on the last $k$ rows. Its coefficient norm in $R_j$ is at least one. This follows by using all $k$ border rows and columns across the rectangle. Each chosen diagonal variable can occur at most once, and each chosen skew variable at most twice. Thus putting these variables first in graded lexicographic order makes the displayed term leading. Its coefficient is independent of $H_{jj}$.

The reduction proving \eqref{I:elim} applies with $t=R_j$, at most $r^2$ shared diagonal unknowns, and the new leading monomials. Even for squared variables, exclusion of each leading monomial bounds at least one chosen exponent by one, giving the same dimension estimate. It yields a polynomial lower bound for at least one $|\det Q^0|$ outside a vanishing fraction of common endpoints. The required exponent depends only on $a'$ and the fixed data. By multilinearity the cost of restoring the corner is
\[
 |\det Q-\det Q^0|\le (r+k)\|T\|(\|Q^0\|+\|T\|)^{r+k-1}
 \le N^{O(1+a')-b'} .
\] Choose the next scale $b'$ large enough to absorb it. The independent endpoint argument at the end of Proposition~\ref{I:common} gives the single-switch estimate. The switched matrix has the original law. This completes the proof.
\end{proof}

\begin{corollary}\label{I:cswitch}
Let $K$ be simple with $I-K$ invertible and with one type of dimension one.
Suppose at least two first returns to that type have nonzero products.
The polynomial bound of Theorem~\ref{I:fixed} holds if $K$ is singular or if
one return has different scalar products for $K$ and $K^{-t}$.
\end{corollary}
\begin{proof}\pf{cswitch}
The scalar type occurs once in a weighted cycle, so it has only one nonzero first return there. Graded conjugacy by $S=\bigoplus S_i$ along a path
$i_0,i_1,\ldots,i_l=i_0$ would give
\[
 (K^{-t})_{i_l i_{l-1}}\cdots (K^{-t})_{i_1 i_0}
 = S_{i_0}K_{i_l i_{l-1}}\cdots K_{i_1 i_0}S_{i_0}^{-1}.
\]
The scalar factors cancel. Apply Theorem~\ref{I:fixed}.
\end{proof}

\Needspace{10\baselineskip}
\section{The free spectrum}\label{I:sec6}
\begin{maintheorem}\label{I:support}
Every square matrix over the complex group ring of a virtually free group in the regular representation satisfies $\supp\mu_T=\spec T$. This holds also for bounded square rational outputs with intermediate Moore--Penrose inverses in the affiliated algebra.
\end{maintheorem}
We use the holomorphic rigidity theorem of Collins, Kitagawa, Miyagawa, Yuan and Zhong \cite{ck}. Their proof for scalar semicircular polynomials can be applied to a bordered pencil when the rational expression is defined at a scalar centre. The next substitution produces this centre.
For free standard semicircles $s,t$ put $q(x)=(1+i\sqrt2x)/(1-i\sqrt2x)$.
The semicircle Cauchy transform gives $h+ah^2=1$ for $h=\tau((1+as^2)^{-1})$, $a\ge0$. At $a=2$, $h=1/2$ and $\tau(q(s))=0$ by symmetry.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[black!30] (0,0) circle(1.2);
\draw[MidnightBlue,line width=2pt] (-141.06:1.2) arc(-141.06:141.06:1.2);
\fill[BrickRed] (0,0) circle(2pt) node[below]{$0$};
\foreach \j in {2,4.3,6.6}{
\node[draw=MidnightBlue,fill=MidnightBlue!5] at (\j,0) {$q(s)$};
\node[draw=BrickRed,fill=BrickRed!5] at (\j+1.04,0) {$q(t)$};}
\node at (4.8,.82) {Alternating centred factors};
\node at (4.8,-.82) {$\tau((q(s)q(t))^n)=0\quad(n\ne0)$};
\draw[->] (8.45,0)--(9.35,0);
\draw[MidnightBlue,line width=2pt] (11,0) circle(1.2);
\node at (11,0) {Haar};
\end{tikzpicture}

\parbox{.96\linewidth}{\small\textbf{Figure 2.} The image of the semicircle law on the arc has barycentre zero. The product is Haar by freeness. Multiplying by a fixed unitary matrix changes the value at the scalar origin while preserving the tracial law.}
\end{center}
\begin{lemma}\label{I:acenter}
Any rational expression defined by bounded inverses at free Haar unitaries can be realized with the same tracial law as a rational expression in free semicircles defined both there and at zero.
\end{lemma}
\begin{proof}\pf{acenter}
By strong convergence off constants \cite[Theorem 3]{bc} choose finite unitaries $Q_j$ of a common size where all indicated inversions exist. Indeed if $D$ is invertible at the limit then $\|I-aD^*D\|<1$ for some $a>0$ and a geometric series gives uniform approximation of the inverse. Induct over the expression along a strongly convergent subsequence. Replace the $j$th letter by $Q_j\otimes q(s_j)q(t_j)$ using disjoint free pairs. At zero this is $Q_j$. Each nontrivial reduced word has zero trace because its second tensor factor does. Faithful tracial laws determine matrix norms by even moments, hence all bounded inversions, spectra and Brown measures.
\end{proof}
\begin{lemma}\label{I:arat}
For a matrix rational expression $R$ defined at zero and at a free semicircular family $s$, the Brown support of $R(s)$ equals its spectrum.
\end{lemma}
\begin{proof}\pf{arat}
Push all adjoints onto coefficients using self-adjoint variables, then evaluate the expression holomorphically. Write $R=C L^{-1}D$ with an affine pencil $L$ invertible wherever the expression is defined. Affine functions are corners of unit triangular inverses. Sums use direct sums, products use two diagonal pencils linked by $-D_1C_2$ above the diagonal, and inversion uses the upper left inverse corner of $\left(\begin{smallmatrix}0&C\\-D&L\end{smallmatrix}\right)$. The pencil
\[
               T(z,x)=\begin{pmatrix}zI&C\\D&L(x)\end{pmatrix}
\]
has the invertibility test of $zI-R(x)$ and logarithm $\ell(L(x))+\ell(zI-R(x))$ by Schur elimination.

Take $s_y=\cosh(y)s+i\sinh(y)t$ with $t$ a further free family and $y$ real and small. Off $\spec R(0)$, left multiplication by $T(z,0)^{-1}$ adds only a harmonic term to the potential and gives
\[
                   I+\sum_j B_j(z)\otimes x_j,\qquad B_j\in M_b(\C(z)),
\]
where $b$ denotes the pencil size. Choose a composition series for the coefficient algebra over $\overline{\C(z)}$. The basis lies in a finite extension. On each simple quotient of dimension $k$, choose $k^2$ words spanning $M_k$ by Burnside's theorem.

Remove the branch values, the poles and the zeros of the change-of-basis and spanning determinants on all sheets. For each nonzero diagonal tuple remove also the zeros of one nonzero entry. The exceptional set is finite. On any simply connected region of its complement, a choice of sheet now gives holomorphic triangularization with irreducible diagonal tuples. Only a one-dimensional quotient can have the zero tuple.

Join a small disk outside the Brown support of $R(s_y)$ to a distant resolvent point in such a region. There every block is invertible at the distant point. Its potential is subharmonic. On the disk their sum is harmonic, so each of their positive Laplacians vanishes.

By \cite[Theorem 5.2]{ck}, for holomorphic nonzero irreducible semicircular coefficients $H_j$ on this domain, invertibility at one point forces invertibility throughout any connected open harmonic region on which $H_jP=PH_j^*$ for every $j$ implies $P=0$. For $y\ne0$ each diagonal tuple has paired coefficients $\cosh(y)B_j',i\sinh(y)B_j'$ with $B_j'$ its diagonal blocks. The two equations force $B_j'P=0$ for all $j$, hence $P=0$. Isolated exceptional spectral points carry positive Brown mass by the trace of the Riesz idempotent, computed by integrating the traced resolvent. This proves the claim for $y\ne0$. At $y=0$ the same reasoning excludes any open disk of spectrum disjoint from the support. For each tuple $H$ the exceptional set is closed by the rank test on $P\mapsto(H_jP-PH_j^*)_j$. Any nonzero solution is invertible by irreducibility, since its image is invariant under the $H_j$. If the set contains a disk then on that disk
\[
 \Tr(H_{j_1}\cdots H_{j_l})
   =\overline{\Tr(H_{j_l}\cdots H_{j_1})}.
\]
Each word trace is both holomorphic and antiholomorphic, hence constant on the entire domain. Fix a base point. Every polynomial relation there persists, since the trace pairing of the relation with every word vanishes and words span the matrix algebra at each point. Evaluation thus induces an automorphism of the matrix algebra, necessarily inner. The tuple stays similar to the base tuple and its pencil is everywhere invertible. For the other tuples shrink the disk to miss the finitely many closed sets of empty interior and apply the rigidity theorem.

For a resolvent point $z_0$ at $y=0$ use
\[
               B(w)=(z_0 I-R(\cos(w)s+\sin(w)t))^{-1}.
\]
Real rotations preserve the joint law, so $B$ is norm-holomorphic and uniformly bounded in a strip about the real axis. Both its spectral radius and its outer Brown radius depend only on $\Im w$. The first is convex in that variable by the decreasing subharmonic approximations $\|B^{2^j}\|^{1/2^j}$. For the second, write $\nu_w=\mu_{B(w)}$ and $m_p(w)=\int|\lambda|^p\,d\nu_w(\lambda)$. For $p>0$ Jensen's formula gives
\[
 m_p(w)=p^2\int_0^\infty r^{p-1}
 \left(\frac1{2\pi d}\int_0^{2\pi}\ell(re^{it}I-B(w))\,dt-\log r\right)dr .
\]
The bracket is $\int\log^+(|\lambda|/r)\,d\nu_w$, vanishes above a common radius and is subharmonic in $w$. Indeed, for holomorphic $T$ and $D=T^*T+\epsilon I$,
\[
 \partial_{\bar w}\partial_w\Tr_\tau\log D
 =\Tr_\tau\!\left(D^{-1}(T')^*(I-TD^{-1}T^*)T'\right)\ge0 .
\]
Take decreasing limits and then circular means. The uniform majorant $\log^+(C/r)$ permits integration. Apply the same formula to $e^{iaw}B(w)$, $a\in\mathbb R$, on each smaller strip. Thus $e^{-pa y}m_p(iy)$ is convex in $y$ for all $a$. Choosing $a$ to equalize the two endpoint values on any interval gives log convexity of $m_p$ (the inverse $B^{-1}$ is bounded). Letting $p\to\infty$ in $m_p^{1/p}$ gives convexity of the outer Brown radius. By continuity the radii agree at zero. Spectral mapping and multiplicativity of the determinant under the same inverse fractional map give equal distances from $z_0$ to both compact sets. Let $z_0$ approach every boundary point, then use the open-disk assertion.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{I:support}]\pf{support}
For a free group the division closure of its group algebra in the affiliated algebra is a skew field. A rank factorization $T=BC$ over it gives
\[
                  T^\dagger=C^*(CC^*)^{-1}(B^*B)^{-1}B^*
\]
for positive rank, so all entries stay in the field. By \cite[Theorem 1.1]{lin} each bounded entry is in the rational closure in the reduced group $C^*$-algebra. It thus admits a realization with bounded inversions. Apply the two lemmas. For finite index use left cosets of the free subgroup. The embedding as monomial matrices over the subgroup preserves normalized trace and affiliated operations, which proves the assertion.
\end{proof}

\begin{corollary}\label{I:afinite}
For any square Laurent matrix $A$ the spectra off constants lie in every fixed
neighbourhood of $\supp\mu_{A(u)}$ with probability tending to one.
Weak convergence in probability to $\mu_{A(u)}$ implies Hausdorff convergence
off constants. Both limits hold if $\spec A(u)$ has empty interior.
\end{corollary}
\begin{proof}\pf{afinite}
We justify the area-zero implication. Write $B=zI-A(u)$.
By introducing a new coordinate with identity pivot for a product, and pivot $u_i$
for $u_i^{-1}$, obtain an affine pencil $L(z)$ equivalent to $B$ plus invertible
blocks. Multiply
$L(z)=A_0+\sum A_i u_i$ by a fresh Haar letter $v$ on the left. In the free
basis $v,vu_i$ the homogeneous dilation has positive branch blocks
\[
 X_i^{-1}=tI+\sum_{j\ne i} A_jY_jA_j^*,\qquad
 Y_i^{-1}=tI+\sum_{j\ne i} A_j^*X_jA_j .
\]
The root blocks $X,Y$ use all indices. The positive solution is unique since
a least two-sided comparison factor $c>1$ between solutions improves strictly
on substitution by the $tI$ terms. Its graph is semialgebraic by real quantifier elimination.

For real $x$ and $y>0$ apply the same homogeneous construction to a linearization
of $B^*B-(x+iy)I$. The identity coefficient of its inverse is the upper corner of
$\lim_{t\downarrow0}Y_0A_0^*X$ since $L^{-1}=(vL)^{-1}v$.
Indeed the branch from the root row to the column at $v^{-1}$ in the dilation
resolvent is $iY_0A_0^*X$ and the resolvent of the dilation $H$ tends to $iH^{-1}$.
Thus $G_z(\zeta)=\Tr_\tau(B^*B-\zeta)^{-1}$ has semialgebraic graph.
For fixed $z$ it is algebraic by analytic continuation from an imaginary interval.
Its measure has a density off finitely many points by Stieltjes inversion. Hence
\[
 z\notin\spec A(u)\quad\Longleftrightarrow\quad
 \exists h>0\ \forall x\in[0,h)\quad\lim_{y\downarrow0}\Im G_z(x+iy)=0 .
\]
A nonzero density on any open subinterval or an atom violates this test.
Consequently the spectrum is semialgebraic and empty interior implies area zero.

Pass to an almost surely strongly convergent subsequence off constants
\cite[Theorem 3]{bc}. On any compact subset of the resolvent, the inverse
norms are eventually bounded by polynomial approximation of $(B^*B)^{-1}$
and a finite cover. Thus all limit points of eigenvalues belong to the spectrum.
If $\nu$ is a weak subsequential limit of the laws off constants, then for $z$ outside the spectrum
\[
 \int\log|z-w|\,d\nu(w)=d^{-1}\ell(zI-A(u))
\]
by convergence of the singular logarithm. For area-zero spectrum this is an
a.e. equality and distributional Laplacians give $\nu=\mu_{A(u)}$.
Whenever the weak limit holds, Theorem~\ref{I:support} gives positive mass to
each disk centred on the spectrum. A finite cover and the subsequence criterion
prove the Hausdorff assertion.
\end{proof}

\begin{theorem}\label{I:uniformfamily}
Let $U^{(N)}$ be finite unitary tuples converging in normalized trace and in norm on all $*$-polynomials to a free Haar tuple $u$. Let $R_a$ be a fixed square rational expression with coefficients continuous in $a$ on a compact metric space $K$. Every inversion in $R_a(u)$ is an ordinary bounded inversion. Suppose $\spec R_a(u)$ has empty interior for each $a$. Then all the finite evaluations exist for $N$ sufficiently large and
\[
 \sup_{a\in K}\left[
 d_{\rm BL}\big(\mu_{R_a(U^{(N)})},\mu_{R_a(u)}\big)
 +d_{\rm H}\big(\spec R_a(U^{(N)}),\spec R_a(u)\big)
 \right]\longrightarrow0,
\]
where the distances are bounded Lipschitz and Hausdorff distance.
\end{theorem}
\begin{proof}\pf{uniformfamily}
For $a_N\to a$, norm and trace convergence extend to $R_{a_N}$ by induction. At an inverse $T^{-1}$ choose $c>\|T\|^2$ with $\|I-T^*T/c\|<1$. The same strict bound, with a common margin, holds eventually in the approximants. The series for $(T^*T)^{-1}T^*$ now converges uniformly. Compactness gives eventual existence on $K$.

Schur elimination as in Lemma~\ref{I:arat} gives a group polynomial matrix $L(z)$ invertible precisely when $zI-R_a(u)$ is invertible. The proof of Corollary~\ref{I:afinite} applied to $L(z)^*L(z)$ makes this spectrum semialgebraic, hence of area zero. Put $X=R_a(u)$ and take either $X_N=R_{a_N}(U^{(N)})$ or $X_N=R_{a_N}(u)$. On compact subsets of the resolvent the same series argument gives spectral exclusion and
\[
 \int\log|z-w|\,d\mu_{X_N}(w)
 \longrightarrow \int\log|z-w|\,d\mu_X(w)
\]
by continuous functional calculus on a common positive interval for $|z-X_N|$. All measures are supported on a common disk. Every weak limit has this potential off the spectrum, hence almost everywhere. Taking the Laplacian proves weak convergence. Theorem~\ref{I:support} and a finite covering give Hausdorff convergence in both cases. The triangle inequality and compactness of $K$ prove the assertion.
\end{proof}

\begin{theorem}\label{I:mp}
Theorem~\ref{I:uniformfamily} holds also with intermediate rectangular Moore--Penrose inverses. At each such step assume that the free argument has closed range and locally constant von Neumann rank on $K$. No uniform gap need be specified. Even without the empty-interior hypothesis, for every sufficiently large $N$ and all $a\in K$, each argument $T_a$ of a Moore--Penrose inverse satisfies
\[
 \rank_\C T_a(U^{(N)})=N\rank_\tau T_a(u),\qquad
 \spec|T_a(U^{(N)})|\subset\{0\}\cup[c,\infty)
\]
for some common $c>0$. Here $\rank_\tau$ uses ordinary matrix trace. All the resulting expressions converge strongly and in trace, uniformly in $a$.
\end{theorem}
\begin{proof}\pf{mp}
\emph{Polynomial matrices.}
Suppose $P_a$ is a rectangular Laurent polynomial matrix with continuous coefficients, closed free range and locally constant free rank. We prove exact rank and a gap along every $a_N\to a$. Remove inverse letters by adjoining unitary pivots, replacing $Ux_j^{-1}V$ by the Schur complement with off-diagonal entries $U,-V$ and pivot $x_j$. The operations and inverses are uniformly bounded along the sequence. Each pivot adds one to free rank and $N$ to finite rank. Thus it suffices to treat ordinary polynomial matrices.

At $a$, factor $P_a=BC$ through $r=\rank_\tau P_a(u)$ columns by the inner rank theorem for free Haar unitaries \cite[Theorem 1.1(iii) and pp.~4--5]{msy}. The case $r=0$ is immediate from the same theorem at $a_N$. Both factors have rank $r$ and closed range at $u$. Indeed $\ker C=\ker P_a$ by equality of dimensions, and $\|P_a\xi\|\le\|B\|\|C\xi\|$. Apply the same argument to $P_a^*$ for $B$. Thus $B^*B$ and $CC^*$ are invertible. Strong convergence gives common lower bounds at $U^{(N)}$, so $P_a(U^{(N)})$ has exactly $rN$ nonzero singular values bounded below by a positive constant. Norm continuity preserves this lower bound up to a factor two at $a_N$. Inner rank at $a_N$ gives the upper bound $rN$ on rank. The argument holds in the free model as well. Reversing the bounded eliminations preserves a uniform gap by the singular value inequalities for multiplication by invertible matrices.

\emph{Eliminating the inverse operations.}
Use systems
\[
                 Lh=Dx,\qquad y=Ex+Ch
\]
with Laurent polynomial blocks. Require $\operatorname{ran}D\subseteq\operatorname{ran}L$, $\ker L\subseteq\ker C$ and $L$ of closed range. The output $y=Tx$ is independent of the solution. Bounded row and column operations using $L^\dagger$ give
\begin{equation}\label{I:mpborder}
 \begin{pmatrix}L&-D\\ C&E\end{pmatrix}
             \ \sim\ L\oplus T,\qquad T=E+CL^\dagger D.
\end{equation}
In particular the border has closed range exactly when $T$ does, and ranks add.

Polynomial operations require only such systems. Sums use separate unknowns. For products feed one output into the next system. The new pivot is block triangular with off-diagonal $-D_2C_1$, eliminated using $L_2L_2^\dagger D_2=D_2$. Adjoint systems use $L^*,C^*,D^*,E^*$ in place of $L,D,C,E$. Thus the pivot ranks add under composition. To impose $T^{-1}x$ solve $Ty=x$ by adjoining the border in \eqref{I:mpborder}. For $T^\dagger x$ impose
\[
             (T^*TT^*)z=T^*x,\qquad y=T^*z .
\]
The first equation is soluble and the second independent of the choice of $z$, by polar decomposition on the closed range. To see the new pivot rank explicitly, first form the system for $[T^*TT^*,-T^*]$ on $(z,x)$, and impose zero output. Its pivot in $(h,z)$ is the border in \eqref{I:mpborder} for the first column block. It therefore adds exactly $\rank_\tau T$ to the internal pivot rank. Appending the output $T^*z$ adds only the rank of its internal pivot.

Induct over the operations. Every pivot has closed free range and locally constant rank by these sums. The polynomial argument applies to each pivot and to the border of every inverse argument. Subtracting the two exact ranks gives the claimed finite rank. In \eqref{I:mpborder} the eliminations are uniformly bounded by the pivot gap, so the border gap gives the gap for $T$. Ordinary inversions exist eventually by the same reasoning. This induction realizes the systems on the finite models as well. On a common gapped interval one can approximate $t\mapsto t^{-1}$, with value zero at zero, by polynomials. Applying this to $T^*T$ in $(T^*T)^\dagger T^*$ proves strong and tracial convergence. Compactness turns the sequential assertions into uniform ones.

Finally the proof of Theorem~\ref{I:support} realizes each fixed bounded free output by ordinary bounded inversions, so its spectrum is semialgebraic as in Theorem~\ref{I:uniformfamily}. For empty interior the potential and support argument there applies without change.
\end{proof}

In both theorems the two distances tend to zero in probability, uniformly over $K$, for independent permutations off the constants. Indeed every subsequence has a further one with almost sure strong and tracial convergence by \cite[Theorem 3]{bc} and the fixed-word trace limit. A countable dense family of polynomials suffices.

\section{From a fixed pencil to a spectral law}\label{I:sec7}
\begin{lemma}\label{I:clip}
For a fixed $K$ satisfying Theorem~\ref{I:fixed}, put $\pi=\bigoplus_i u_i\otimes I_{E_i}$ in the corresponding type notation. Then
\[
           N^{-1}\log|\det(\Pi-K)|\longrightarrow\ell(\pi-K)
\]
in probability.
\end{lemma}
\begin{proof}\pf{clip}
The free logarithm is nonnegative. Indeed $\pi^* K$ is rotation invariant in law, so averaging its Brown potential on the unit circle integrates $\log^+|w|$ against its Brown law, by Jensen's formula. Thus there is no kernel. Its singular distribution at zero is $O(s^\gamma)$ for some $\gamma>0$. To recall the algebraicity argument, the self-adjoint dilation of $\pi-K$ is a matrix nearest-neighbour operator on the free tree with a constant diagonal block. For the resolvent at $1/z$ divide the diagonal Green matrices by $z$. If $D$ is the diagonal block and $A_j$ are the oriented edge blocks, the matrices on branches with one parent edge omitted solve
\[
      F_i=(I-zD-z^2\sum_{j\ne i}A_j F_{\bar j}A_j^*)^{-1},
\]
with $\bar j$ the reverse label. At $z=0$ the right side is constant, so the algebraic implicit function theorem gives algebraic functions. The root formula uses all edges. Stieltjes inversion and Puiseux expansion give a power bound, since away from finitely many points the measure has analytic density and the leading exponent of any nonzero density at zero exceeds $-1$ by integrability.

For degree $l\ge1$ the expected normalized trace of a polynomial $f$ on the Hermitian dilation differs from the free trace by at most $Cl^4\|f\|_\infty/N$ on a common spectral interval. Indeed, as in \cite[\S7]{hh}, each trace walk with $v$ distinct sites and $h_i$ distinct consistent matches per type contributes a constant times $(N)_v/(N\prod_i(N)_{h_i})$ using falling factorials. Connectivity gives $v\le1+\sum h_i$. Thus for $N>l$ the difference is $Q(1/N)/R(1/N)$ with $R(t)=\prod_i\prod_{j=0}^{l-1}(1-jt)$, $\deg Q=O(l)$ and $Q(0)=0$ by fixed-word convergence. A nontrivial reduced word fixes a given site with probability $O(1/N)$ by exposure up to the first repeated site. On $[0,1/n_0]$, $n_0=\lceil C_0 l^2\rceil$ sufficiently large, $1/2\le R\le1$. At reciprocal integers $|Q|\le2\|f\|_\infty$, with grid spacing at most $1/n_0^2$. Markov's inequality on this interval gives
\[
 \|Q\|_\infty\le2\|f\|_\infty+n_0^{-2}\|Q'\|_\infty
 \le 2\|f\|_\infty+\frac{2(\deg Q)^2}{n_0}\|Q\|_\infty .
\]
Choose $C_0$ so the last coefficient is at most $1/2$. Integrating from $0$ to $1/N$
gives $|Q(1/N)|\le8n_0(\deg Q)^2\|f\|_\infty/N$ for $N\ge n_0$. For smaller $N$ the trivial bound suffices.

Use Bernstein approximation of degree $\lfloor N^{1/8}\rfloor$ to a linear cutoff between absolute values $h$ and $2h$. Binomial variance bounds the error by $O(N^{-1/16}/h)$. Thus expected mass below $h$ is $O(h^\gamma+N^{-1/32})$ down to $N^{-1/32}$. Let $F_N$ be the normalized singular distribution, $h_0=N^{-1/32}$ and $a>1$ large enough for Theorem~\ref{I:fixed}. For $\epsilon>h_0$ the expected cost is
\begin{align*}
 \E\int_{N^{-a}}^\epsilon F_N(h)\frac{dh}{h}
 &\le a\log N\,\E F_N(h_0)+C\int_{h_0}^\epsilon(h^\gamma+h_0)\frac{dh}{h}\\
 &\le C'\epsilon^\gamma+O_a\big((h_0^\gamma+h_0)\log N\big).
\end{align*}
With probability tending to one the part below $N^{-a}$ is zero.
First pass to the limit for $\log(s\vee\epsilon)$ by moments, then let $\epsilon\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:positivepencil}]\pf{positivepencil}
We transfer the logarithm at each fixed generic $z$. Put $D=M(z,0)$. Realize $M(z,X)$ by a finite path for every nonconstant monomial, with one state for each letter occurrence:
\[
 M(z,X)=D+C(I-\mathcal X L)^{-1}\mathcal X B_0,\qquad
             \mathcal X=\diag_j(I_{E_j}\otimes X_j).
\]
Here $L$ is strictly upper triangular in a homogeneous basis. Put a unit transition between successive occurrences and factor each matrix coefficient between the ends, using parallel paths for rank-one summands, with all entries polynomial in $z$. Take $X_j=P_j^{-1}$, which has the same joint law as $P_j$. For $K(z)=L-B_0D^{-1}C$ Schur elimination gives
\[
          \det M(z,X)=\det(D)^N\det(I-\mathcal X K(z)).
\]
The corresponding absolute free determinant identity holds with exponent one on the first factor. The logarithms contributed by $U,V$ converge per site to their free values by moments and uniform norm bounds on their polynomial inverses.

Take a composition series for $K(z)$ and the type projections over an algebraic closure of $\C(z)$. In a homogeneous basis adapted to it the diagonal factors are simple. Outside finitely many points all basis data specialize locally holomorphically on algebraic branches. Simplicity persists by choosing words spanning full matrix algebras and excluding zeros and poles of their basis determinants. Omit zero-dimensional types. Since $M(z,1)$ is generically invertible by its original presentation, $I-K'$ is invertible for every factor $K'$ almost everywhere.

\subsection*{Two obstructions excluded by the characteristic pencil}
In fact the pencil is invertible at generic $z$ on \emph{every} finite permutation tuple. The exceptional sets have countable union since $U,V$ are units and the original characteristic polynomial is monic. If a simple factor preserved a graded nondegenerate bilinear form and had a type of odd dimension, Lemma~\ref{I:parity} would give a singular evaluation already on two sites. The full triangular determinant would vanish there. Thus the parity obstruction is absent.

For a weighted cycle the product $c$ of its weights has modulus different from one almost everywhere. To see this, use commuting indeterminates $t=(t_1,\ldots,t_b)$ in the determinant factorization. For each simple factor put $R(t)=\det(I-\diag_j(t_j I)K')$ on its own type spaces. Their product is $\det M(z,t)/\det D$. The top $z$ coefficient of $\det M(z,t)$ is a nonzero scalar times a monomial, since the scalar determinants of $U,V$ are Laurent units. Taking projective limits of all the factor polynomials on a branch towards infinity gives monomials only. Indeed one can normalize each coefficient vector separately and pass to a subsequence. Their product is nonzero and projectively a monomial, so each factor limit is a monomial. A weighted cycle gives $R=1-c t^r$ with $r$ the vector of its type dimensions and $c$ equal to $\det K'$ up to a fixed sign. If the cycle case with $|c|=1$ occurred on a set of positive area, holomorphicity of the determinant would make $c$ constant on a branch. The coefficient identity for $R$ then persists by analytic continuation, contradicting the monomial limit.

A zero factor contributes zero logarithm. A weighted cycle contributes the determinant of $I-cW$ for a nonempty word $W$ by block elimination. Since $|c|\ne1$, moments suffice by the gap $|1-|c||$. For every other factor apply Lemma~\ref{I:clip}, using that $\mathcal X$ is unitary. Adding logarithms and undoing the two initial multiplications proves convergence of the characteristic potentials in probability at almost every $z$.

All finite laws $\nu_N$ are supported on one disk $B_M$. For their potentials
$U_N(z)=\int\log|z-w|\,d\nu_N(w)$, Jensen and translation give
\[
 \int_{B_R}|U_N|^2\,dA
 \le\sup_{|w|\le M}\int_{B_R}|\log|z-w||^2\,dA(z)
 \le2\pi\int_0^{R+M}r|\log r|^2\,dr .
\]
Truncate $|U_N-U|$ at height $T$ for the limiting potential $U$. The truncated
integral tends to zero in mean by bounded convergence and the remaining mean is $O_R(1/T)$.
Thus for every smooth test supported on $B_R$,
\[
 \E|\nu_N(\phi)-\mu_{A(u)}(\phi)|
 \le(2\pi)^{-1}\|\Delta\phi\|_\infty\E\int_{B_R}|U_N-U|\,dA\to0.
\]
Approximation on $B_M$ gives weak convergence in probability. Deleting the constants changes the law by $O(N^{-1})$ in total variation. Strong convergence off constants \cite[Theorem 3]{bc} gives uniform invertibility on compact subsets of the resolvent by polynomial approximation to the inverse of the squared modulus and a finite covering. Conversely every disk centred on the limiting spectrum has positive limiting mass by Theorem~\ref{I:support}. A second finite covering proves the Hausdorff assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:law}]\pf{law}
For positive words take $U=V=I$ and $k=0$. The constant determinant $\det(zI-A(0))$ is monic, so Theorem~\ref{I:positivepencil} applies. Changing a free basis is a bijection on finite permutation tuples by the inverse word substitution, and it preserves the free trace.
\end{proof}

\begin{corollary}\label{I:rational}
Both limits hold for a square rational expression in the positive letters, formed by sums, products and matrix inversions, if all indicated inversions exist at zero, at the all-ones scalar tuple and at free Haar unitaries. The last inversions are bounded. Finite expressions are defined with probability tending to one.
\end{corollary}
\begin{proof}\pf{rational}
Write the expression as $C_0 L_0(X)^{-1}D_0$ by the construction of Lemma~\ref{I:arat}. Its affine pencil is invertible at all three tuples. Strong convergence off constants gives uniform bounds for all finite inversions with probability tending to one, by the argument in Lemma~\ref{I:acenter}. The constant mode is covered by the scalar hypothesis. Use the positive pencil
\[
                 M(z,X)=\begin{pmatrix}zI&C_0\\D_0&L_0(X)\end{pmatrix}.
\]
Its logarithm differs from the desired one by the logarithm for $L_0$, which converges by the uniform bounds. The determinants at zero and at the all-ones tuple are generically nonzero. Exclude the countably many finite characteristic roots for tuples where $L_0$ is invertible. A simple factor with a parity obstruction would then force singularity with probability at least $1/2$, impossible.

For the cycle step, on the algebraic parameter curve for the factor, existence of a homogeneous cyclic basis is constructible. Indeed for each type order it is the projection of the polynomial conditions for a change of basis with nonzero determinant and nonzero successive weights. A constructible subset of an irreducible algebraic curve is finite or cofinite. Thus occurrence of a weighted cycle with unit product modulus on a set of positive area would give a cycle generically on a component, with constant product by holomorphicity. Take a generic point above sufficiently large $|z|$. The full pencil is then invertible at free Haar unitaries, whereas the cycle block reduces to $I-cW$ with $|c|=1$ and $W$ a nontrivial free word. Its spectrum contains zero because $W$ is Haar. This is impossible since an invertible triangular matrix over a finite von Neumann algebra has invertible diagonal blocks. With these two changes the proof of Theorem~\ref{I:positivepencil} applies on the events of uniform boundedness, setting the finite outputs equal to zero off these events.
\end{proof}

\Needspace{10\baselineskip}
\begin{research}\label{question-1}
Does Theorem~\ref{I:law} hold for every square matrix over the complex free group algebra, allowing both orientations of each permutation in the same polynomial?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{II}{Unperturbed permutations and the bilinear obstruction}{37}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p37:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p37:#1}, \hyperref[p37:proof:#1]{proof on p.~\pageref*{p37:proof:#1}}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ga}{\Gamma}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\smin}{s_{\min}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\section{One permutation per coordinate}\label{p37:sec1}
Let $S_1,\ldots,S_m,P_1,\ldots,P_b$ be independent uniform permutations on $N$ sites, represented by permutation matrices. Write $S=(S_1,\ldots,S_m)$ and $\Pi=\diag(P_i)$. Lower case $s,p_i,\pi$ denotes the corresponding free model with freely independent Haar unitaries and the group trace. A group polynomial means an element of the complex group ring of the free group on the indicated letters. Thus the inverse of each letter is allowed.

\begin{maintheorem}\label{p37:brown}
Let $F,U,V$ be square matrices of order $b$ of group polynomials in $m$ letters. Suppose $U,V$ are invertible over this group ring. The empirical eigenvalue distribution of
\[
                         F(S)+U(S)\Pi V(S)
\]
converges weakly in probability to the Brown measure of $F(s)+U(s)\pi V(s)$ with normalized matrix trace.
\end{maintheorem}

In particular for every scalar polynomial $f$ the theorem applies to $f(S)+P_1$. Every letter in $f$ may occur in any number of words and at any position. For instance it applies to
\[
            S_1S_2S_1^{-1}S_2^{-1}+S_1^2S_2^3+P_1 .
\]
The three letters may be replaced by any three members of a free basis. Exchanges, inversion and multiplication of one generator by another are bijections on tuples of permutations and preserve the free trace in the limit. The corresponding rank condition in the matrix result is explicit. If the independent terms are $u_i(S)P_i v_i(S)$, the columns $u_i$ and rows $v_i$ must each form a basis over the group ring.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.3\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Repeated generators&Theorem~\go{brown} and the feedback law in Theorem~\go{feedback}.\\
A fixed matrix&Theorem~\go{test} gives the two signs. Lemma~\go{log} gives the logarithm.\\
One forced equation&Lemmas~\go{growth}, \go{entropy} and \go{scalar} exclude point masses.\\
Two forced equations&Proposition~\go{local} forces a local inverse. Lemma~\go{forms} recovers the form.\\
\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\foreach \j/\yy in {1/2.6,2/1.3,3/0}{
 \node[circle,draw=MidnightBlue,fill=MidnightBlue!5,inner sep=3pt] (a\j) at (0,\yy) {$j_{\j}$};
 \node[circle,draw=teal,fill=teal!6,inner sep=3pt] (b\j) at (4,\yy) {$i_{\j}$};
}
\draw[BrickRed,->] (a2)--(b1);
\draw[BrickRed,->] (a2)--(b2);
\draw[->] (a1)--(b1);
\draw[->] (a3)--(b2);
\draw[->] (a3)--(b3);
\draw[BrickRed,dashed,rounded corners] (3.5,.76) rectangle (4.5,3.09);
\node[above] at (0,3.12) {Change $x_{j_2}$};
\node[above] at (4,3.12) {Affected rows $R$};
\node[anchor=west,align=left] at (5.25,2.45) {$w=Kx,\quad v=K^t y$};
\node[anchor=west,align=left] at (5.25,1.36) {Fix the other inputs.\\Outside $R$, $y$ has\\countably many choices locally.};
\node[anchor=west] at (5.25,.1) {$K^t u=e_{j_2},\quad\supp u\subset R$};
\draw[->,BrickRed] (4.53,1.25) to[bend right=26] (5.26,.17);
\end{tikzpicture}
\caption{A test on a single column. The equations for $v$ away from $j_2$ constrain the remaining coordinates of $y$ on $R$. In the drawing the two exterior columns pin both coordinates separately. An atom of a mixed response at either row requires a nonzero direction of variation there. Such a direction would solve the displayed equation, which the two exterior columns forbid.}\label{p37:picture}
\end{figure}

\smallskip

Bordenave and Collins \cite{bc} prove strong convergence of permutation matrices on the complement of constants. To recover nonnormal eigenvalues one must integrate the logarithm down to the smallest singular values. He and Huang \cite{hh} use a transposition to compare adjacent matrices in a regular digraph. Here the transposition also tests the sum of the forward and transpose responses. For the forward and transpose equations
\[
  \Pi x=K_N x,\qquad \Pi^t y=K_N^t y,
\]
the same transposition acts on both responses. In Figure~\ref{p37:picture}, keeping the two exterior coordinates of $v$ fixed forces both coordinates of $y$ on $R$ to be fixed.

\section{The obstruction at a fixed matrix}\label{p37:sec2}

Let $\Ga$ be a countable group with random or deterministic right actions on $N$ sites along a sequence tending to infinity. For each $g\ne1$ suppose the number of its fixed sites is tight. Put $S_g x(a)=x(ag)$, extend linearly to $\C\Ga$, and let $\Pi$ be independent of the action. Assume its $b$ permutations are independent uniform. Write $K$ for a matrix of order $b$ over $\C\Ga$ and $K_N$ for its evaluation. In the group algebra $\sharp$ transposes and inverts the group letters without conjugating the scalars. The augmentation $\aug K$ sets all letters equal to one.

Draw an edge $i\to j$ when $K_{ij}\ne0$. In this section and through the proof of Theorem~\ref{p37:test} assume strong connectivity and at least one row with two or more terms, counting different group elements separately within each entry. We call this the branching case. Assume also
\[
                            \det(I-\aug K)\ne0 .
\]
Otherwise there is a constant kernel. Write $B=\Pi-K_N$ and $s_1\le s_2\le\cdots$ for its singular values.

\begin{maintheorem}\label{p37:test}
There is a finite $a$ such that $s_2>N^{-a}$ with probability tending to one. Unless a constant nonsingular diagonal matrix $J$ satisfies
\begin{equation}\label{p37:ob}
                               K^\sharp J K=J ,
\end{equation}
one also has $s_1>N^{-a}$ with probability tending to one. If such a form exists put $O=\Pi^{-1}K_N$. Each sign of $\det O$ has probability $1/2$ for $N\ge2$. With probability tending to one,
\[
 \begin{array}{ll}
   \det O\ne(-1)^{bN}&\Longrightarrow\quad \dim\ker B=1,\\
   \det O=(-1)^{bN}&\Longrightarrow\quad s_1>N^{-a}.
 \end{array}
\]
\end{maintheorem}

The condition is a finite system of linear equations in the diagonal entries, followed by the requirement that none vanish. In particular in the free scalar case two distinct terms suffice to exclude the form. Indeed in a bi-order the largest term of $K^\sharp K$ is the product of the inverse of the smallest group element in $K$ and the largest. This coefficient cannot cancel.

We use the infinite matrix on the indices $(i,g)$, $g\in\Ga$, whose action is
\[
           (Kx)_i(g)=\sum_{j,h}K_{ij,h}x_j(gh) .
\]
Its transpose is $K^\sharp$. Neighbourhoods of this matrix of any fixed radius are seen without identifications at all but a tight number of sites of the finite action. Indeed each unwanted identification fixes a site under a nonidentity element of a fixed finite set.
\section{Entropy of the matched labels}\label{p37:sec3}

We allow a bounded number of exceptional indices chosen independently of the matching conditional on the action. For $u>0$ put $E_u=\{(i,v):|x_i(v)|\ge u\}$.

\begin{lemma}\label{p37:growth}
For some $L>1$ and $c,\eta,\delta>0$ the following holds with probability tending to one, simultaneously for all $x,u$. If $|(Bx)_i(v)|\le cu$ away from the exceptions and $1\le k=|E_u|\le\delta N$, then $|E_{u/L}|\ge(1+\eta)k$. The assertion holds for $B^t$ as well.
\end{lemma}
\begin{proof}\pf{growth}
Each large coordinate gives a matched pair of equal values of $x$ and $w=\Pi x$. Call its two ends marked. Connect two ends if they occur in the same row of $w-K_Nx$ before matching. The degree is bounded. Discard components meeting an exceptional equation or the bounded neighbourhoods of the sites where the deterministic columns have identifications. Conditional on the action and exceptions, first suppose at most $J_0$ ends are grounds for discarding a component. This number is tight.

For every fixed $\epsilon>0$, with high probability every such selection leaves at least $(1-\epsilon)k$ components for $k\le\delta N$ with $\delta$ small. Indeed for $r$ retained components choose the first ends in at most $\binom{2bN}r$ ways. Discarded components can be rooted in the $J_0$ specified ends. Connected sets of $j$ ends through a root have at most $C^j$ choices by a doubled tree walk. Including size choices costs at most $2^{J_0} C^{2k}$. The probability of matching given endpoint sets with $k_i$ pairs of type $i$ is $\prod_i\binom N{k_i}^{-1}\le(k/N)^k$. If $\mathcal B_k$ denotes the failure event, then
\[
 \Prb(\mathcal B_k\mid\text{action, exceptions})
 \le2^{J_0} C^{2k}(k/N)^k
 \sum_{r\le(1-\epsilon)k}\binom{2bN}r
 \le2^{J_0}\big(C'(k/N)^\epsilon\big)^k.
\]
Choose $C'\delta^\epsilon<1/2$. Sum by dominated convergence at fixed $J_0$, then increase the cutoff on $J_0$.

If fewer than $\eta k$ new pairs enter at threshold $u/L$, only $O(\eta k)$ retained components meet a new end in a common equation. Elsewhere a singleton is impossible since it has a nonzero coefficient in some row and all other terms there cost $O(u/L+cu)$. In a component of size two the corresponding columns must be proportional, since independent pairs have bounded left inverses from a finite list. Choose $L$ large and $c$ small. There are no pairs of two $w$ ends. A mixed pair requires an entire column of $K$ consisting of a single term.

All but $O((\epsilon+\eta)k)$ ends must lie in mixed pairs. Indeed the retained components away from new ends each consume at least two ends. The excess beyond two controls all ends in components of size at least three, and equality of the two end counts controls pairs of two $x$ ends. If this were possible for arbitrarily small $\epsilon,\eta$, a limit of the normalized type counts would be a probability supported on the single-term columns and invariant under the transition from each such column to its row. A closed cycle of these columns contradicts branching and strong connectivity. Use $K^\sharp$ and inverse permutations for the transpose.
\end{proof}

Choose $0<\beta<1$ with $L^\beta<1+\eta$ for both systems. Maximize $u^\beta |E_u|$ at $u=l(x)$ for $x\ne0$. Then
\begin{equation}\label{p37:scale}
       l(x)\ge\|x\|_2(bN)^{-1/2-1/\beta}.
\end{equation}
If the residual off the exceptions is at most $cl(x)$ then $|E_{l(x)}|>\delta N$. Dividing by $l(x)$ gives empirical tails at most $b R^{-\beta}$ in each type for $R\ge1$, with positive mass away from zero in at least one type.

Read arrays at a uniform site and its translates. By the tail bounds, diagonal extraction gives subsequential laws of the labels on $\Ga$ invariant under left translation. Every fixed finite list of equations passes to the limit when the normalized errors vanish outside a bounded set. We need estimates for all arrays chosen after seeing the permutations.

\begin{lemma}\label{p37:entropy}
On events of probability tending to one, every sequence of matched labels of the preceding tail bound has the following properties in every such limit. Assume the indicated equations in the limit.
\begin{enumerate}
\item For $w=\Pi x$ with $w=Kx$ in the limit, every finite set of distinct $x$ coordinates has joint law absolutely continuous with respect to the product of its marginals. The assertion allows vector labels and a matrix of linear maps on those labels.
\item For matched labels $(x,v)\mapsto(w,y)$ with $w=Kx$ and $v=K^\sharp y$ in the limit, condition on the whole field $x$. For almost every $x$, on each finite set of distinct indices the conditional law of $y$ is absolutely continuous with respect to
\[
                   \bigotimes_{i,g}\mathcal L(y_i(g)\mid w_i(g)).
\]
The product uses single-site conditioning, with $w=Kx$.
\end{enumerate}
If the matched symbols are finite, and each output symbol is a function of a fixed finite neighbourhood of input symbols in the limit, the input symbols are independent across all distinct coordinates. The same holds with the matching reversed.
\end{lemma}
\begin{proof}\pf{entropy}
Fix finite partitions, common to matched ends in each type. Prescribe the histograms of finitely many finite windows of the resulting arrays, including their one-site laws $p_i$. For a class of pairs of arrays with these histograms, give all its members equal weight before matching. Its entropy satisfies
\begin{equation}\label{p37:cost}
          H(\text{arrays})\ge N\sum_i H(p_i)-o(N)
\end{equation}
whenever the class is realized, with probability tending to one simultaneously over classes. Indeed the matching probability is $\prod_i\frac{\prod_a(Np_i(a))!}{N!}$. Use Stirling's formula and a union bound over polynomially many histograms. A diagonal sequence handles all fixed windows and alphabet sizes. This is a count of symbol arrays and therefore works even for partitions chosen later.

For a product law $\nu=\bigotimes_j\nu_j$, a joint law $P$ and windows $\mathcal W$
of maximum incidence $m$, the chain rule and convexity give
\begin{align*}
 \sum_{W\in\mathcal W}\KL(P_W\|\nu_W)
 &=\sum_{W\in\mathcal W}\sum_{j\in W}
 \E\KL(P_{j\mid W\cap[1,j)}\|\nu_j)\\
 &\le m\sum_j \E\KL(P_{j\mid [1,j)}\|\nu_j)=m\KL(P\|\nu).
\end{align*} The assertion also holds conditionally given other arrays, with a reference product depending on them.

Quantize complex coordinates by square cells of mesh $\rho$. Use a translated nested grid with null boundaries for the limiting laws. We first work with finite truncations, keeping all cells in a box and one exterior symbol. The uniform tail bound gives finite entropy of each full grid by summing over dyadic annuli. Thus inequalities for fixed joint entropies pass to the full grids after the empirical limit, by increasing the truncation. Conditional entropies of finite windows are differences of such entropies. Borel symbol partitions in a limit may also be approximated by continuity sets in the finitely many marginals. All statements below about fixed records use \eqref{p37:cost} before these passages.

For part 1 the divergence of the input arrays from the independent product of the $p_i$ is $N\sum_i H(p_i)-H(\text{input})$, at most the conditional entropy of the outputs given the inputs plus $o(N)$. Bound the latter by the sum over sites of the conditional entropy of each output given its required input cells. Record these local histograms and use concavity on pooling the sites. In the limit this is bounded per site independently of mesh since the linear combination of cells has diameter $O(\rho)$. For each fixed window use the sublist inequality and convexity on averaging its translates. Each index occurs only a bounded number of times. Discard the vanishing fraction of translates with identifications, which costs $o(1)$ at fixed finite alphabet. The limiting window divergence is bounded independently of mesh. Refinement gives absolute continuity by monotone convergence of relative entropy. For finite output symbols determined by the input neighbourhood the cost is zero, proving the independence assertion.

For part 2 give $x,w$ mesh $\delta$ and $v,y$ mesh $\rho$. The entropy of $x,w$ is at most $N\sum_i H(x_i)+O(N)$, and the extra entropy of $v$ given $y$ is $O(N)$ by the same local calculation. Here one-site entropies refer to pooled cell labels, and the bounds on cost per site hold in the limit independently of both meshes. Write the right side of \eqref{p37:cost} using the output pairs. Since $w_i$ and $x_i$ have equal marginal laws, we obtain
\[
              N\sum_i H(y_i\mid w_i)-H(y\mid x,w)\le O(N).
\]
More precisely before passage to the limit the right side is the sum of the two local cell costs just described plus $o(N)$. The left side is the expected conditional divergence of the $y$ array from the product of the empirical single-site kernels given the corresponding $w$ cells. Apply the conditional sublist inequality to translates of any fixed list of $y$ labels. Retain any finite window of $x,w$ containing the corresponding $w$ labels. Dropping the other conditioning labels and pooling translates can only decrease divergence by convexity, since the reference kernels depend only on retained labels. Include this joint histogram among the records. The bound depends on the $y$ list and is independent of the size of the conditioning window. Equivalently the limiting divergence on that window is the sum of the individual $H(y_i\mid w_i)$ over the list minus the entropy of the list given the window. At fixed $\rho$ refine $\delta$ and exhaust the field, using convergence of conditional entropies for a countable variable of finite entropy. The resulting comparison is with the product of the exact single-site kernels on the $\rho$ cells. Now refine $\rho$. This gives the assertion since $w$ is a function of $x$.
\end{proof}
\section{What a mixed atom forces}\label{p37:sec4}

\begin{lemma}\label{p37:scalar}
Under the scalar hypotheses of Lemma~\ref{p37:entropy}, either the limiting field vanishes or every input and output marginal is atomless.
\end{lemma}
\begin{proof}\pf{scalar}
Mark a scalar label when it takes a value in the countable set of atoms of its type. An output mark forces every contributing input to be marked, almost surely. For the independent product this follows by fixing all but one input, and absolute continuity transfers the implication. Along each edge the marking probability therefore cannot decrease from row to column. Strong connectivity makes the probabilities equal and the implications equalities almost surely. Each output mark is thus a translate of an input mark. The last assertion of Lemma~\ref{p37:entropy} makes the input marks independent. Two distinct inputs in a branching row have equal marks, forcing common probability zero or one.

At probability one the inputs themselves are independent. Indeed in part 1 of the entropy proof the conditional cell cost tends to zero. Choose finitely many output values of total mass at least $1-\epsilon$. For small mesh the output disk contains at most one of them. The entropy bound is the binary entropy of $\epsilon$ plus $O(\epsilon)$ for $0<\epsilon<1/2$.

Taking an independent sum cannot increase the largest mass of any summand. Thus all maxima have a common value $p>0$. If $p<1$, equality in a sum of two nonconstant terms forces both to have finite support, by conditioning on one term and using finiteness of the maximizing set of the other. In a sum of more terms group the others together and use that the maximum of any partial sum is at most $p$. Finiteness of the support of a sum implies finiteness of each independent summand's support. Thus a branching row has finite support and finiteness propagates to all types. Support cardinality cannot decrease in forming an independent sum and increases strictly with two nonconstant terms, by ordering a generic real projection. This contradicts connectivity. Hence the labels are deterministic and the constant equation forces zero.
\end{proof}

Take matched pairs as in part 2 of Lemma~\ref{p37:entropy}, now with both scalar systems nonzero in the limit. Their scalar marginals are atomless by Lemma~\ref{p37:scalar}, applied in both directions. For an index $j$ of the infinite matrix put $R_j=\{i:K_{ij}\ne0\}$, now indexing individual sites as well as types.

\begin{proposition}\label{p37:local}
Suppose for each type some mixed functional of its output pair has an atom. Then for every column $j$ there is a solution of
\begin{equation}\label{p37:transpose}
             K^\sharp u=e_j,\qquad \supp u\subset R_j.
\end{equation}
Consequently $K$ is invertible over $\C\Ga$.
\end{proposition}
\begin{proof}\pf{local}
Mark $y_i$ when its value is an atom of its conditional law given $w_i$. Mark $v_j$ analogously given $x_j$. Conditional atoms form measurable countable sets. For instance map the scalar space into $[0,1]$ by a Borel isomorphism and test the rational quantiles of the conditional law. A mixed atom gives positive marking probability, since a specified value of the functional prescribes $y_i$ given $w_i$.

Condition on the whole field $x$. Then a mark at $v_j$ forces marks at all $y_i$ for $i\in R_j$ by $v=K^\sharp y$ and the product comparison in Lemma~\ref{p37:entropy}. This is the same countable-set test as for scalars, now with countable sets depending on the conditioning field. The mark of a pair is the same function on the two matched sides, by equality of pair laws. Connectivity makes the inclusions equalities. Apply the finite-symbol independence assertion to the reversed matching. A column with two terms exists by counting terms, so the marking probabilities are one. In particular $y_i$ belongs almost surely to a countable set depending just on $w_i$, and $v_j$ to one depending just on $x_j$.

Fix $j$ and suppose \eqref{p37:transpose} fails. Set $R=R_j$. In fact $K^\sharp$ has no nonzero finitely supported kernel. If $K^\sharp u=0$ then $u^t w=0$. For each $i$ the values of $w_i$ also belong almost surely to a countable set depending only on $y_i$. This follows by interchanging the two systems in the preceding mark argument. The joint law of any finite list of $y_i$ is absolutely continuous relative to the independent product by Lemma~\ref{p37:entropy}. Under this product the probability that the allowed $w_i$ values satisfy a given nontrivial linear relation is zero. Fix all $y$ labels but one with nonzero coefficient. For the last $y_i$ its conditional atom set would have to meet a fixed countable set. The probability of containing any fixed value is zero by atomlessness of $w_i$. This proves the assertion.

Let $T$ be the union of the column neighbours of rows $R$, excluding $j$. For $u$ supported in $R$,
\[
 (K^\sharp)_{T,R}u_R=0\ \Longrightarrow\
 K^\sharp u=c e_j\ \Longrightarrow\ c=0\ \Longrightarrow\ u=0.
\]
The middle implication is failure of \eqref{p37:transpose}. Thus $(K^\sharp)_{T,R}$ has full column rank. For $\ell\in T$ write
\[
       \sum_{i\in R}K_{i\ell} y_i
                  =v_\ell-\sum_{i\notin R}K_{i\ell} y_i .
\]
The right sides belong to countable sets depending on a finite list of $x$ coordinates excluding $x_j$. Indeed $v_\ell$ uses $x_\ell$ only for its atom set, and for every outside row $i$ the label $w_i$ does not involve $x_j$. A left inverse now restricts all $y_i$, $i\in R$, to countably many possibilities given the same list. At any such row $w_i$ has a nonzero coefficient of $x_j$. Thus a prescribed mixed value of $(w_i,y_i)$ forces $x_j$ into a countable set depending on the other coordinates. This is impossible by the finite product comparison for $x$. This proves \eqref{p37:transpose}.

Choose solutions for columns at the identity and translate. The resulting right inverse of $K^\sharp$ belongs to the group ring matrix algebra. In the finite group von Neumann algebra a square matrix with a right inverse has a left inverse by the trace dimension formula. Faithfulness of the regular representation makes the identity valid over the group ring.
\end{proof}

\begin{lemma}\label{p37:forms}
If a mixed functional has an atom in every type in the same limiting field, then \eqref{p37:ob} holds. Moreover, if \eqref{p37:ob} fails there exists a single type, depending only on $K$, in which no mixed functional can have an atom in any nonzero paired limit.
\end{lemma}
\begin{proof}\pf{forms}
The argument with conditional marks needs a positive probability in only one type, since it propagates by connectivity. Thus any mixed atom excludes a finitely supported kernel of $K^\sharp$. If some column fails \eqref{p37:transpose}, the last test of Proposition~\ref{p37:local} excludes mixed atoms at every incident row. This provides the asserted type in this case.

Otherwise let $J_0=(K^\sharp)^{-1}$ over the group ring. The paired input $(x,v)$ determines $(w,y)$ by $K,J_0$, so the first product comparison of Lemma~\ref{p37:entropy} applies to the pairs. Write a mixed direction as $w_i+c y_i$ with $c\ne0$. Distinct directions in a type have disjoint atomic events up to null sets, since intersection would confine the pair to a countable set. If some direction has an atom, the largest probability of taking an atomic value over all directions and types is positive and attained, with finitely many maximizing directions.

A maximizing direction in row $i$ forces the corresponding event at each contributing input pair. Its direction there is given by the coefficient vector $(K_{ij,h},c(J_0)_{ij,h})$. This follows by the product comparison, grouping by distinct input pairs. Each nonzero vector must be mixed by scalar atomlessness. Thus the supports agree in that row and every contributing direction maximizes, with equality of the events. Along each edge of $K$ the direction parameter is multiplied by a fixed nonzero scalar. The maximizing sets are therefore nonempty in every type and the maps between them are bijections by strong connectivity.

Label a pair by its maximizing atomic direction, with a further symbol for the complement. Each output symbol is a relabelling of one translated input symbol. The input symbols are independent by Lemma~\ref{p37:entropy}. Equality of atomic events at two distinct inputs to the branching row forces maximal probability one. Hence each type has a unique direction $c_i$ and
\[
               c_i(J_0)_{ij,h}=K_{ij,h}c_j .
\]
This is \eqref{p37:ob} with $J=\diag(c_i^{-1})$.
\end{proof}
\section{A switch and a logarithm}\label{p37:sec5}

\begin{proof}[Proof of Theorem~\ref{p37:test}]\pf{test}
Choose any type if \eqref{p37:ob} holds, and otherwise choose the type in Lemma~\ref{p37:forms}. For a uniform pair of distinct sites in it put $a=e_i-e_j$ on the corresponding indices and $b_0=\Pi^t a$. Switching these two images changes $B$ to $B'=B-a b_0^t$.

Choose $a_0>2+1/\beta$. With probability tending to one every unit vector with $\|Bx\|\le N^{-a_0}$ has a vanishing fraction of coordinates in any disk of radius $N^{-a_0}$ in each type, and likewise for $B^t$. Otherwise normalize by \eqref{p37:scale} and extract a nonzero limit with an atom, contrary to Lemma~\ref{p37:scalar}. Tightness allows the disk centres to vary. If $r$ is a least unit right singular vector of $B$ and $l$ a least unit left singular vector of $B'$ with fixed rules for ties, then
\[
                |l^*a|\,|b_0^t r|\le s_1(B)+s_1(B').
\]
Conditional on the original matching $b_0$ is a uniform difference, and conditional on the switched matching so is $a$. Apply the disk estimate to $r$ and to $\bar l$ for the transposed switched system. For $a_1>2a_0+2$ the two minima are both at most $N^{-a_1}$ with probability tending to zero. Since $s_1(B')\le s_2(B)$, this proves the second singular value assertion.

Under \eqref{p37:ob} the matrix $O$ preserves the bilinear form with matrix $J\otimes I_N$. Its determinant has equiprobable signs by permutation parity. Eigenvalues pair reciprocally with multiplicity, so the sign different from $(-1)^{bN}$ forces an eigenvalue one. The switch exchanges signs. The joint estimate on the two minima gives the conclusion.

In the other case write $G=B^{-1}$ and $H=\Pi G$ on invertibility. Consider
\[
            x=Ga,\qquad y=G^t b_0,\qquad
           (H+H^t)a=\Pi x+y .
\]
The exceptional sites for the first response are prescribed. Those for the second are also independent of the matching conditional on the action, since $a$ was chosen uniformly. Both norms are bounded below since $B$ is uniformly bounded. Divide by the larger of the two scales $l(x),l(y)$. Both tail bounds hold and at least one limit is nonzero. The labels $(x,\Pi^t y)$ match $(\Pi x,y)$ and the equations $w=Kx$, $v=K^\sharp y$ hold in the limit. If only one system survives, the limiting sum is atomless by Lemma~\ref{p37:scalar}. If both survive, use Lemma~\ref{p37:forms}. Thus for an independent uniform difference $a'$ of the same type and $a_2>2+1/\beta$,
\[
          \Prb\{ B\text{ invertible},\ |(a')^t(H+H^t)a|
                                        \le4N^{-a_2}\}=o(1).
\]

For fixed permutations give the ordered pairs with $|1-a^t H a|\le N^{-a_2}$ density $p$ in the full square, with $p=0$ on singularity. Two independent rows and columns of this square have all four corners marked with probability at least $p^4$, by Cauchy--Schwarz twice. Coincidences cost $O(1/N)$. Indeed, with $q_{ij}=1-(e_i-e_j)^t H(e_i-e_j)$ and $M_{ij}$ the marking indicator,
\begin{align*}
 \E_{i,k,j,l} M_{ij}M_{il}M_{kj}M_{kl}
 &=\E_{i,k}(\E_j M_{ij}M_{kj})^2
 \ge (\E_j(\E_i M_{ij})^2)^2\ge p^4,\\
 q_{ij}-q_{il}-q_{kj}+q_{kl}
 &=(e_i-e_k)^t(H+H^t)(e_j-e_l).
\end{align*}
The left difference has modulus at most $4N^{-a_2}$ on a marked rectangle. Hence $\E p^4=o(1)$. On $s_1(B)>N^{-a_1}$ and an unmarked pair,
\[
               \|(B')^{-1}\|\le N^{a_1}+2N^{2a_1+a_2}
\]
by the rank-one inverse formula. On the other samples use the vanishing probability of a marked pair and the joint estimate on the adjacent minima. The switched matrix has the original law.
\end{proof}

For the remainder of the paper use $\Ga=\mathbb F_m$ with its generators acting by independent uniform permutations. Every fixed nonidentity reduced word has expected fixed site count $O(1)$ by exposing a path from a given site. Before its first repeat a reduced path queries a fresh match, so the chance of a repeat is $O(1/N)$ for fixed length. Write $\Delta$ for the Fuglede--Kadison determinant with ordinary matrix trace times the group trace, and $D^+$ for the product of nonzero finite singular values.

\begin{lemma}\label{p37:log}
For a branching block as in Theorem~\ref{p37:test}, including the obstructed case,
\[
             N^{-1}\log D^+(\Pi-K_N)
                     \ \longrightarrow\ \log\Delta(\pi-K(s))\ge0
\]
in probability.
\end{lemma}
\begin{proof}\pf{log}
The free logarithm is nonnegative for every $K$. Indeed $\pi^{-1}K(s)$ has rotationally invariant Brown measure by rotation of the independent letters. Averaging its potential on the unit circle gives the integral of $\log\max(1,|\xi|)$ against this law \cite{b37-hs}. Thus the free matrix is injective. Its singular mass below $h$ is $O(h^\gamma)$ for some $\gamma>0$ by algebraicity of the free group resolvent \cite[\S3]{b37-sau}. Equivalently, inversion of the algebraic Cauchy transform of the squared singular distribution gives a convergent Puiseux density on a sufficiently small open interval at zero, with integrable leading power and no atom at zero.

We adapt the walk count in the proof of \cite[Lemma 7.1]{hh}. For the normalized spectral laws $\nu_N,\nu$ of the Hermitian dilations and a polynomial $f$ of degree $l\ge1$ on a common bounding interval,
\[
               \left|\E\int f\,d\nu_N-\int f\,d\nu\right|
                   \le C l^4\|f\|_\infty/N .
\]
Each trace walk uses at most $L=O(l)$ matches. With $v$ distinct sites and $h_i$ distinct consistent matches by letter, a pattern has factor $(N)_v/(N\prod_i(N)_{h_i})$ in falling factorials. Connectivity gives $v\le1+\sum h_i$. Thus for $N>L$ the difference is $P(1/N)/R(1/N)$ with
\[
           R(t)=\prod_{i=1}^{m+b}\prod_{j=0}^{L-1}(1-jt),
           \qquad \deg P\le(m+b)L,\qquad P(0)=0 .
\]
The zero follows by the fixed word argument, which also gives moment convergence in probability. On $[0,1/n_0]$, $n_0=\lceil C_0 l^2\rceil$ for large $C_0$, one has $1/2\le R\le1$. On reciprocal integers $|P|\le2\|f\|_\infty$. The grid spacing is at most $1/n_0^2$. Markov's polynomial inequality gives
\[
 \|P\|_\infty\le 2\|f\|_\infty+n_0^{-2}\|P'\|_\infty
 \le 2\|f\|_\infty+\frac{2((m+b)L)^2}{n_0}\|P\|_\infty .
\]
Choose $C_0$ so that the last coefficient is at most $1/2$. Since $P(0)=0$,
$|P(1/N)|\le8n_0((m+b)L)^2\|f\|_\infty/N$ for $N\ge n_0$.
For $N<n_0$ the bound by $2\|f\|_\infty$ suffices.

Take the Bernstein polynomial of degree $\lfloor N^{1/8}\rfloor$ of a cutoff equal to one on $[-h,h]$ and zero outside $[-2h,2h]$, linear between. Its uniform error is $O(1/(h\sqrt l))$ by binomial variance. The expected fraction below $h$ is therefore $O(h^\gamma+N^{-1/32})$ for $N^{-1/32}\le h\le1$. Put $h_0=N^{-1/32}$,
$F_N(t)=N^{-1}\#\{j:s_j\le t\}$ and choose $a>1$ large enough for
Theorem~\ref{p37:test}. For $\epsilon>h_0$ we have
\begin{align*}
 \E\int_{N^{-a}}^\epsilon F_N(t)\frac{dt}{t}
 &\le a\log N\,\E F_N(h_0)
    +C\int_{h_0}^\epsilon(t^\gamma+h_0)\frac{dt}{t}\\
 &\le C'\epsilon^\gamma+O_a((h_0^\gamma+h_0)\log N).
\end{align*}
The integral is the difference of the two normalized logarithms clipped at
$\epsilon$ and $N^{-a}$. With probability tending to one the only possible
singular value below $N^{-a}$ is a single zero in the obstructed sign case.
Consequently
\[
 \left|\frac1N\log D^+(B)-\frac1N\sum_j\log(s_j\vee N^{-a})\right|
       \le a\frac{\log N}{N}
\]
on this event. Take $N\to\infty$ at fixed $\epsilon$ using moments for the
continuous cutoff, then $\epsilon\downarrow0$ by the integral estimate and
the corresponding free bound $C\epsilon^\gamma/\gamma$.
\end{proof}
\section{Spectral parameters and feedback}\label{p37:sec6}

Decompose the support graph of a matrix $C$ into strongly connected diagonal blocks. A singleton with no loop may be ignored. A nonbranching block with edges is a cycle with one group term per edge. Its scalar product below means the product of the coefficients of these terms.

\begin{maintheorem}\label{p37:feedback}
Let $C,V,W,D$ be matrices over $\C\mathbb F_m$ of respective sizes $b\times b$, $r\times b$, $b\times r$, $r\times r$. Suppose $D$ satisfies a nonzero scalar polynomial identity. Let $E_N$ be invertibility of $\Pi-C(S)$. Its limiting probability is zero if $I-\aug C$ is singular or some cycle block has scalar product a root of unity. Otherwise it is $2^{-q}$, where $q$ counts the branching diagonal blocks satisfying \eqref{p37:ob}.

Whenever the limit is positive, condition on $E_N$. The empirical eigenvalue distribution of
\[
              D(S)+V(S)(\Pi-C(S))^{-1}W(S)
\]
converges weakly in probability to Brown measure of the corresponding affiliated operator at $s,\pi$. If the limit is one the conclusion is unconditional, with arbitrary convention on the singular event.
\end{maintheorem}

Suppose $K_z$ is a matrix of group polynomials with coefficients rational in $z$. Off a finite exceptional set the support and the block structure are fixed. Suppose that for almost every $z$, $I-\aug K_z$ is invertible and $\Pi-K_z(S)$ is invertible on events under consideration of probability bounded below. In particular this applies after restricting to such events when invertibility there holds up to probability tending to one.

For each branching diagonal block, Lemma~\ref{p37:log} gives the ordinary logarithm on the invertible samples. For a monomial cycle, elimination gives in absolute value the determinant of $I-c(z)U_N$, where $U_N$ is a uniform permutation conditional on $S$ since the cycle uses each of its own private letters once. Its free version is Haar. If $|c(z)|\ne1$, convergence follows by continuity on the circle. The only remaining case on a set of positive area is a constant coefficient product of modulus one, by analyticity. The finite absolute determinant of this cycle is independent of $z$ and the free logarithm is zero. Thus after division by all such positive factors the normalized logarithm converges in probability to the free logarithm for almost every $z$. In the free model block triangular factorization uses injectivity and integrability of the positive logarithm of the inverses, as follows from nonnegativity of each log determinant and the elimination rules of \cite[Propositions 2.5 and 2.6]{b37-hs}.

\begin{proof}[Proof of Theorem~\ref{p37:brown}]\pf{brown}
Take $K_z=U^{-1}(zI-F)V^{-1}$. At augmentation and for $|z|$ large, $K_z$ has inverse of norm $O(1/|z|)$, hence the same holds for every diagonal block in its generic triangular decomposition. Thus $I-\aug K_z$ is generically invertible. No diagonal block can satisfy \eqref{p37:ob} on a set of positive area. Indeed its augmented determinant would have square one there and hence identically, impossible at infinity. Likewise there is no persistent unit-modulus cycle. By Theorem~\ref{p37:test} and the preceding analysis the ordinary logarithm converges at almost every $z$ with probability tending to one of invertibility. The factors $U,V$ and their inverses are uniformly bounded polynomials in unitaries, so their logarithms converge by moment convergence. This proves pointwise convergence in probability of the normalized characteristic logarithm to the free Brown potential.

If the eigenvalues lie in $B_M$, the probability potential $U_N$ satisfies
\[
 \int_{B_R}|U_N|^2\,dA\le
 \frac{1}{bN}\sum_{\lambda}\int_{B_R}|\log|z-\lambda||^2dA(z)
 \le 2\pi\int_0^{R+M}r|\log r|^2\,dr.
\] From every subsequence take a further one with almost everywhere convergence for almost every sample, by integrating probabilities of fixed errors on disks and choosing summable errors. This gives local $L^1$ convergence. Applying the distributional Laplacian divided by $2\pi$ proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p37:feedback}]\pf{feedback}
A constant kernel is deterministic. In a cycle with scalar product of order $k$, a uniform permutation cycle of length divisible by $k$ gives singularity. The number of such cycles of length at most $N/2$ has mean $\sum_{jk\le N/2}1/(jk)$ and variance equal to that mean by counting disjoint cycles. It is positive with high probability. Without torsion the block is always invertible. The obstructed branching blocks have independent fair signs conditional on $S$, by disjointness of the private letters. Theorem~\ref{p37:test} gives the stated limit.

Suppose it is positive. Put
\[
 T_N(z)=\begin{pmatrix}zI-D(S)&V(S)\\W(S)&\Pi-C(S)\end{pmatrix},
 \qquad
 K_z=C+W(zI-D)^{-1}V .
\]
The scalar polynomial identity expresses $(zI-D)^{-1}$ as a polynomial in $D$ with coefficients rational in $z$. The corner is therefore invertible except at finitely many parameters, with uniform norm bounds there for each fixed parameter and convergence of its logarithm. Also $K_z\to C$ coefficientwise at infinity, so $I-\aug K_z$ is generically invertible. On $E_N$ the determinant of $T_N(z)$ has degree $rN$ with nonzero leading coefficient. Exclude the countable set of roots over all finite samples and sizes. Schur elimination now gives invertibility of $\Pi-K_z(S)$ on $E_N$.

Divide $|\det T_N(z)|$ by the product $a_N$ of persistent unit-modulus cycle factors above. This is a positive constant on $E_N$ for each sample. The preceding convergence gives
\[
 N^{-1}\log(|\det T_N(z)|/a_N)
      \ \longrightarrow\ \log\Delta(zI-D(s))+\log\Delta(\pi-K_z(s))
\]
in conditional probability for almost every $z$. Free elimination in the other order writes the right side as $\log\Delta(\pi-C(s))+\log\Delta(zI-X)$ for the indicated free operator $X$. This is an additive constant plus $r$ times its normalized Brown potential \cite[Theorem 2.7]{b37-hs}.

Write $u_N=N^{-1}\log(|\det T_N|/a_N)$. On any sufficiently large fixed
circle the first elimination bounds all remaining factors by the coefficient
norms there, so $\sup_{|z|\le R}u_N(z)\le C_R$ by the maximum principle.
From every subsequence choose a further one with convergence a.e. for almost
every sample as above. For a sample of this kind write
\[
 u_N(z)=c_N+N^{-1}\sum_{j=1}^{rN}k(z,\xi_j),\qquad
 k(z,\xi)=\log\frac{|z-\xi|}{\max(1,|\xi|)}.
\]
For $R\ge1$, $|\xi|>2R$ implies $|k|\le\log2$ on $B_R$. For $|\xi|\le2R$,
\[
 \|k(\cdot,\xi)\|_{L^2(B_R)}
 \le\left(2\pi\int_0^{3R}x\log^2 x\,dx\right)^{1/2}
         +|B_R|^{1/2}\log(2R).
\]
The circle mean of $k$ is zero on $|z|=1$. At any point $z_0$ of finite convergence,
\[
 u_N(z_0)-r\log(1+|z_0|)\le c_N
 =\int_0^{2\pi}u_N(e^{i\theta})\,\frac{d\theta}{2\pi}\le C_1.
\]
Hence $\sup_N\|u_N\|_{L^2(B_R)}<\infty$ along this sample, giving local $L^1$
convergence. On $E_N$ the zeros are the finite eigenvalues. Thus
$(2\pi r)^{-1}\Delta u_N$ converges vaguely to the Brown probability measure,
hence weakly. The subsequence criterion proves convergence in conditional probability.
\end{proof}

\begin{research}\label{question-2}
Does Theorem~\ref{p37:feedback} hold for every matrix $D$ over the group ring? In this case eliminating $zI-D$ can create infinitely supported rows. The finite column test in Figure~\ref{p37:picture} uses both the finite set of affected rows and the fact that the other rows do not see the changed input.
\end{research}
\par\endgroup

\begingroup
\piece{III}{Curvature of the potential and the full spectrum}{39}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p39:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p39:#1}, \hyperref[p39:proof:#1]{proof on p.~\pageref*{p39:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\TT}{\mathcal T}
\newcommand{\M}{\mathcal M}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spc}{\sigma}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ga}{\Gamma}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\smin}{s_{\min}}
\newcommand{\KL}{\operatorname{D}}
\section{The spectrum in a gap of the Brown measure}\label{p39:sec1}

Weak convergence of eigenvalue measures ensures that every disk of positive limiting mass eventually contains eigenvalues, with high probability. Strong convergence bounds the spectra from outside by the spectrum of the limiting operator. For a nonnormal limit these two sets need not agree. Collins, Kitagawa, Miyagawa, Yuan and Zhong \cite{b39-gue} prove equality for polynomials in free semicircular variables. We prove it for two families of free group matrices.

Let $s_1,\ldots,s_m,p_1,\ldots,p_b$ be free Haar unitaries in their tracial von Neumann algebra $\M$, with canonical trace $\tau$. Put $\pi=\diag(p_1,\ldots,p_b)$. Let $F,U,V$ have sizes $n\times n,n\times b,b\times n$, respectively, over the complex group ring of the $s$ variables. Write
\begin{equation}\label{p39:model}
     X=F+U\pi V=F+\sum_{j=1}^b u_j p_j v_j,
\end{equation}
where $u_j$ is a column and $v_j$ a row. We use the ordinary matrix trace tensored with $\tau$, denoted by $\TT$, for $\log\D A=\TT\log |A|$. Write $\mu_X$ for Brown measure, normalized to mass one. Thus $\log\D(zI-X)$ is $n$ times its logarithmic potential. We use the spectrum in the matrix von Neumann algebra, equivalently in the reduced group $C^*$-algebra.

\begin{maintheorem}\label{p39:support}
For \eqref{p39:model} the following inclusions also admit a direct proof by variation of the potential. Part~I proves equality of support and spectrum in greater generality. Here we identify the contribution separated from the spectrum of the background. In particular,
\[
          \supp\mu_X\ \subseteq\ \spc(X)\
                       \subseteq\ \supp\mu_X\cup\spc(F).
\]
The first inclusion is equality if $F$ has finite spectrum. It is also equality, for arbitrary $F$, if $b=n$ and $U,V$ are invertible in the reduced group $C^*$-algebra.
\end{maintheorem}

\begin{maintheorem}\label{p39:hausdorff}
Replace all the letters in \eqref{p39:model} by independent uniform permutation matrices on $N$ sites. Restrict to the orthogonal complement of the constants in each coordinate. The resulting spectra converge to $\supp\mu_X=\spc(X)$ in Hausdorff distance in probability under either hypothesis below.
\begin{enumerate}
\item $U,V$ are square and invertible over the group ring.
\item $F$ is annihilated by a nonzero scalar polynomial, with arbitrary conformable $U,V$.
\end{enumerate}
\end{maintheorem}

For $F=0$, $U=I$ and $V=K$ arbitrary, the limit of the largest eigenvalue modulus is $\sqrt{\rho(W(K))}$, where $W(K)_{ij}=\tau(K_{ij}^*K_{ij})$.
Indeed the free words in $(\pi K)^m$ record all intermediate types and old words.
Therefore $\TT(|(\pi K)^m|^2)=\mathbf1^t W(K)^m\mathbf1$, and the length
inequality below changes the norm by at most a polynomial factor. For invertible
$K$ in the reduced algebra the least modulus tends to $1/\sqrt{\rho(W(K^{-1}))}$.
Apply the same calculation to $\pi^{-1}K^{-1}$, truncating the geometric series
for $(K^*K)^{-1}K^*$ at degree $m^2$ after positive scalar rescaling. The error
after raising to the $m$th power is $O(e^{-c m^2})$. Otherwise zero lies in the spectrum.

\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question}&\textbf{Result and proof}\\\midrule
Which gaps are preserved?&Theorems~\go{support} and \go{hausdorff}.\\
How does one letter enter?&Lemma~\go{rowlog} writes the potential as a maximum. Lemma~\go{curvature} bounds the curvature of every interior term.\\
Why is the comparison strict?&Proposition~\go{strict} excludes equality even at an endpoint of the maximization.\\
How are the other entries bounded?&Lemma~\go{cyclebound} uses a Fourier coefficient and the directed graph of nonzero entries.\\
What changes with feedback?&Corollary~\go{regularfb} handles a constant response and a triangular inverse.\\
\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\node[draw,rounded corners,inner sep=5pt] (x) at (0,0) {$x$};
\node[draw,rounded corners,inner sep=5pt] (y) at (3.1,0) {$y=W B x$};
\node[draw,rounded corners,inner sep=5pt] (w) at (8.35,0) {$(y,d y)$};
\draw[->,thick,MidnightBlue] (x)--node[above] {$WB$} (y);
\draw[->,thick,MidnightBlue] (y)--node[above] {$d=a v B^{-1} W^{-1}$} (w);
\draw[->,teal,thick] (x.south) to[out=-65,in=-115] node[below,black] {$A x=(W B x,a v x)$} (w.south);
\end{tikzpicture}
\caption{The closure of the image of the column operator is the graph of $d$. The factor $W^{-2}=uu^*+\epsilon I$ keeps all directions during differentiation. At the limit the squared row norm $dd^*$ becomes $a^2hh^*$.}\label{p39:graph}
\end{figure}

\section{Removing one generator}\label{p39:sec2}

The division closure of the complex free group ring is a division ring \cite{lin}. We can therefore work over this ring with a central indeterminate $z$. Each rational function defined formally over the division ring can be evaluated away from finitely many complex points. Indeed central polynomials admit left and right division with remainder. Common right multiples also follow by linear dependence of the right multiples of bounded degree. Thus a rational function has a right fraction representation. A nonzero polynomial has finitely many central complex roots by Vandermonde interpolation. Applying the same observation to the intermediate denominators justifies the assertion. For instance $zI-A$ is invertible over the rational function field by elimination or expansion at infinity. Its inverse specializes to the affiliated inverse away from a finite set.

\subsection*{Rational entries and square summability}
Write $x=C T^{-1}D$ with polynomial matrices and $T$ invertible in the affiliated
algebra. Such a representation follows by using block sums, upper triangular
products with off-diagonal $-D_1 C_2$, and the top left inverse block of
$\left(\begin{smallmatrix}0&C\\-D&T\end{smallmatrix}\right)$ for inversion.
A rank factorization
$EF$ over it gives $(EF)^\dagger=F^*(FF^*)^{-1}(E^*E)^{-1}E^*$ for positive rank.
The singular distribution of $T$ has a gap or a positive power bound at zero
by the algebraic trace theorem for $T^*T$ \cite[\S3]{b37-sau} and Puiseux expansion of
its Stieltjes density. Thus $T^{-1}$ and $x$ have integrable positive logarithm.
The argument applies to the inverse of any invertible rational entry.

Suppose $x\in L^2$. On the left Cayley tree let $P$ cut the cone of words ending
in a fixed letter. The commutator with any polynomial matrix has finite rank,
since a bounded propagation path crossing the cut must start near its edge.
For $f$ in the dense domain of $T^{-1}D$ put $y=T^{-1}Df$. Then
\[
 TPy-DPf=[T,P]y+[P,D]f .
\]
If this residual is zero then $Pf$ belongs to that domain and $CPy=xPf$.
Thus $CPy-xPf$ factors through a fixed finite dimensional residual space
on the subdomain where both $f,Pf$ are admissible. To pass to all matrix
entries use the bounded regularization $x_\epsilon=(I+\epsilon xx^*)^{-1}x$:
\[
 x_\epsilon=(C,0)
 \begin{pmatrix}T&\epsilon DD^*\\-C^*C&T^*\end{pmatrix}^{-1}
 \binom D0 .
\]
The formula follows by elimination. For these bounded outputs the difference
factors through the residual on the whole dense domain, because $x_\epsilon Pf$
is always defined. Adding $[P,C]y$ in the corresponding enlarged system proves a
uniform commutator rank bound. Now $x_\epsilon\to x$ in $L^2$.

Let $c_w$ be the Fourier coefficients extended by zero on forbidden strings.
For nonempty $v,w$ with reduced concatenation, the entry from $w^{-1}$ to $v$
is $c_{vw}$. The two sites lie across the cone cut for the last letter of $v$.
Partition by this letter and the first letter of $w$ and take limits of minors.
Thus $(c_{vw})_{v,w}$ has finite rank, including the empty row and column.
Appending letters acts linearly on the row span, giving $c_w=\xi A_w\eta$ for
finite matrices. Consequently
\[
 \sum_w|c_w|^2 z^{|w|}=(\xi\otimes\bar\xi)
 (I-z\sum_a A_a\otimes\bar A_a)^{-1}(\eta\otimes\bar\eta).
\]
The series is bounded in the unit disk by $\|x\|_2^2$, so rationality gives
exponential decay of the squared shell sums. The length inequality
$\|\sum_{|w|=n}c_w w\|\le(n+1)(\sum_{|w|=n}|c_w|^2)^{1/2}$
follows by grouping convolution by the number of cancelled letters and
applying Cauchy--Schwarz to the common string at each split.
Thus the Fourier truncations converge exponentially in operator norm.

We use multiplicativity on the class with integrable positive logarithm \cite[Proposition 2.5]{b37-hs}.

Fix $i$ and abbreviate $p=p_i$, $u=u_i$, $v=v_i$. Put
\[
 B=zI-X+upv,\qquad G=zI-X,\qquad
 h=vB^{-1}u,\quad h'=-vB^{-2}u.
\]
Here $h'$ is the formal derivative. Exclude finitely many values so the inverses exist as affiliated operators and each of $h,h'$ is either identically zero or nonzero at every remaining point. If $h$ is nonzero, $h'$ is nonzero too, by the first nonzero term of the expansion of $h$ at infinity, which has negative degree.

\begin{lemma}\label{p39:rowlog}
At every remaining point,
\begin{align}
 L(z):=2\log\D G &=\max_{0\le s\le1} H_s(z),\label{p39:maxi}\\
 H_s(z)&=2\log\D B+\tau\log(1-s+s h^*h).\notag
\end{align}
\end{lemma}
\begin{proof}\pf{rowlog}
Block elimination gives $\D G=\D B\,\D(1-ph)$. The latter factor is the determinant at one for an $R$-diagonal variable. The polar unitary of nonzero $h$ belongs to the algebra without $p$, so multiplying it on the left by $p$ gives a Haar unitary free from $|h|$. For $h=0$ the formula is immediate. For nonzero $h$, Haagerup and Schultz \cite[Theorem 4.15]{b37-hs} give the values at the two endpoints when $\|h\|_2\le1$ or $\|h^{-1}\|_2\le1$. Otherwise their parameter $d>0$ satisfies
$\tau((d^2+h^*h)^{-1})=1/(1+d^2)$
and their formula is $2\log\D(1-ph)=\tau\log(d^2+h^*h)-\log(1+d^2)$. These are precisely the endpoint and stationary conditions for the concave function in \eqref{p39:maxi}, with $s=1/(1+d^2)$ at the stationary point.
\end{proof}
\section{Curvature in the interior and at the endpoints}\label{p39:sec3}

For a disk $D$ of centre $z_0$ and radius $r$ let $m_D f$ be the circle average on its boundary. Write
\[
        d\nu_D(z)=\frac2\pi \log\frac{r}{|z-z_0|}\,dA(z)
\]
inside $D$, with $dA$ planar area. This is the weight for $\partial_{\bar z}\partial_z$ in Green's formula for $m_D f-f(z_0)$.

\begin{lemma}\label{p39:curvature}
For every closed disk avoiding the finite exceptional set and $0<s<1$, put $a=\sqrt{s/(1-s)}$. Then
\begin{equation}\label{p39:curv}
 m_D H_s-H_s(z_0)\ \ge\
 \int_D\left\|(1+a^2hh^*)^{-1/2}\,a h'\,
                  (1+a^2h^*h)^{-1/2}\right\|_2^2\,d\nu_D .
\end{equation}
\end{lemma}

The problem is that $B^{-1}$ may be unbounded at every point of the disk. To see the curvature, first include all input directions of $B^{-1}$ and only afterwards let the weight of the extra directions tend to zero.

\begin{proof}\pf{curvature}
For $\epsilon>0$ put $W=(uu^*+\epsilon I)^{-1/2}$ and $A=\binom{WB}{av}$. For $\delta>0$ set $Q=A^*A+\delta I$. Trace differentiation gives
\[
 \partial_{\bar z}\partial_z\TT\log Q
   =\TT\big((I-AQ^{-1}A^*)A'Q^{-1}(A')^*\big)\ge0.
\]
Indeed $\partial_z\TT\log Q=\TT(Q^{-1}A^* A')$ by cyclicity, and $A$ is holomorphic. Apply Green's formula after subtracting $2\log\D W$ and adding $\log(1-s)$.

At fixed $\epsilon$, let $\delta$ decrease to zero. The new potential decreases to
\[
 2\log\D B+\tau\log(1+dd^*)+\log(1-s),\qquad d=a v B^{-1}W^{-1}.
\]
This follows by factoring $A=\binom I d WB$ in the affiliated algebra and using equality of the nonzero singular distributions of $d$ and $d^*$. For the curvature, $I-AQ^{-1}A^*$ tends to the orthogonal projection onto the complement of the graph of $d$. Indeed the closure of the image of $A$ is that graph, since it lies in it and both projections have trace $n$ by injectivity of $WB$ and the graph parametrization. Equivalently their range projections agree by the invertible right factor $WB$ in the affiliated algebra.

Writing $J=\binom I d$, the complementary projection is
$\binom{-d^*}I(1+dd^*)^{-1}(-d,\ I)$.
In the limit $A'=J' WB+J W$ and the projection kills the second term. Since
\[
               WB(A^*A)^{-1}(WB)^*=(I+d^*d)^{-1},
\]
the limiting curvature has lower bound
\[
                \|(1+dd^*)^{-1/2}d'(I+d^*d)^{-1/2}\|_2^2,
           \qquad d'=-a v B^{-2}W^{-1}.
\]
Here and below take limits in measure and use lower semicontinuity of the squared trace norm. More explicitly the positive trace on the right of the differentiation formula is the squared norm of $(I-AQ^{-1}A^*)^{1/2}A'Q^{-1/2}$. All factors converge in measure by spectral calculus and continuity of affiliated multiplication. The stated reduction with $J$ then follows by taking the product with the adjoint.

As $\epsilon\downarrow0$ the potential decreases to $H_s$ since $dd^*\downarrow a^2hh^*$ in the sense of positive forms on a common core, with convergence in measure. Equivalently one can use the identity
$dd^*=a^2hh^*+\epsilon a^2 v B^{-1}(B^{-1})^*v^*$
in the affiliated algebra and monotonicity of singular values. The logarithms at $\epsilon=1$ are integrable. In the squared norm use
\[
 d'(I+d^*d)^{-1}(d')^*
       =d'(d')^*-d'd^*(1+dd^*)^{-1}d(d')^*.
\]
The three products $dd^*,d'd^*,d'(d')^*$ converge in measure to the corresponding products for $a h,a h'$. This gives the integrand of \eqref{p39:curv}. Both limiting steps use Fatou's lemma on the disk. On the boundary the potentials decrease from a bounded upper majorant, and at the centre their limits are finite. This proves \eqref{p39:curv}.
\end{proof}

\begin{proposition}\label{p39:strict}
At a nonexceptional point outside $\supp\mu_X$ one of the two strict inequalities holds:
\[
                       \|h\|_2<1\qquad\text{or}\qquad
                       h\ne0,\quad\|h^{-1}\|_2<1 .
\]
\end{proposition}
\begin{proof}\pf{strict}
If $h=0$ there is nothing to show. Otherwise take a disk as in Lemma~\ref{p39:curvature} within the complement of the support. Since $L$ is harmonic there, the right side of \eqref{p39:curv} is at most $L(z_0)-H_s(z_0)$. It is strictly positive by $h'\ne0$ and injectivity of the weights. Thus only an endpoint can maximize \eqref{p39:maxi}.

The two relevant endpoint differences are related by
\[
 H_1-H_s=-\tau\log\big(sI+(1-s)(h^*h)^{-1}\big)
 \quad(h\ne0).
\]
At a maximum at zero the right derivative gives $\|h(z_0)\|_2^2\le1$. Divide the inequality by $s$ and send $s\downarrow0$. The upper bound tends to $1-\|h(z_0)\|_2^2$, whereas the lower limit is at least $\int_D\|h'\|_2^2\,d\nu_D>0$ by Fatou. At a maximum at one, divide by $1-s$ and let $s\uparrow1$. Now the upper bound tends to $1-\|h(z_0)^{-1}\|_2^2$. Indeed the difference of the endpoint potentials reduces to the same difference at zero with $h$ replaced by its inverse. The lower limit is at least the integral of
\[
                   \|(hh^*)^{-1/2}h'(h^*h)^{-1/2}\|_2^2,
\]
again strictly positive. The endpoint derivatives follow by monotone convergence of the secant slopes of the scalar logarithms. All the expressions under the integrals are measurable, for example by using bounded regularizations of the inverses. This proves strictness.
\end{proof}
\section{The off-diagonal entries}\label{p39:sec4}

Let $Y=V G^{-1}U$ at a point outside the support and the finite exceptional sets for all the letters. Entries are elements of the division ring. Draw the directed edge $i\to j$ when $Y_{ij}\ne0$.

\begin{lemma}\label{p39:cyclebound}
Every entry on a directed cycle is bounded. All diagonal entries are bounded.
\end{lemma}

\begin{proof}\pf{cyclebound}
The edge relation is transitive. In fact change $p_j$ to $-p_j$. This is a trace preserving automorphism, and the rank-one inverse formula changes $Y_{ik}$ by
\[
              -Y_{ij}\,(1+2p_jY_{jj})^{-1} 2p_jY_{jk}.
\]
The denominator is invertible by invertibility of both full matrices over the division ring. If $Y_{ik}=0$ it remains zero. Hence $Y_{ij}$ or $Y_{jk}$ must vanish.

It is enough to bound pairs of opposite entries. Use the notation of Section~III.2 with the removed letter now indexed by $j$. Write
\[
    R=v_i B^{-1}u,\qquad S=vB^{-1}u_i,\qquad
    Z=(p^{-1}-h)^{-1}.
\]
Elimination gives
\begin{align*}
 Y_{jj}&=h(1-ph)^{-1},&
 Y_{ii}&=v_i B^{-1}u_i+R Z S,\\
 Y_{ij}&=R Z p^{-1},&
 Y_{ji}&=p^{-1}Z S .
\end{align*}
If $\|h\|_2<1$, then $h$ is bounded and the expansion
\[
                     Z=p+p h p+p h p h p+\cdots
\]
converges in operator norm. Indeed $\|(ph)^k\|_2=\|h\|_2^k$ by reduced words, first for polynomials and then by norm approximation in the other letters. Truncate the exponentially convergent word expansion of $h$ at degree $k^2$. The error in the power is $O(e^{-c k^2})$ for some $c>0$. The degree is $O(k^3)$ so the length inequality of Section~III.2 costs only a polynomial factor. The same reasoning when $d=h^{-1}$ satisfies $\|d\|_2<1$ gives
\[
                     Z=-d-d p^{-1}d-d p^{-1}d p^{-1}d-\cdots .
\]
In either case $Y_{jj}=p^{-1}(Z-p)p^{-1}$ is bounded.

For $i\ne j$ apply the rotations $p\mapsto e^{i\theta}p$ to the bounded entry $Y_{ii}$. Its Fourier coefficient at frequency one in the first case, or minus one in the second, is respectively
\[
                           R p S,\qquad -R d p^{-1} d S.
\]
To justify taking a coefficient before $R,S$ are known bounded, compress on the left by the cutoff $1_{[0,m]}(|R^*|)$ and on the right by $1_{[0,m]}(|S|)$. These projections are fixed by the rotation. The compressed constant term is bounded by subtraction. The norm convergent series gives the stated coefficient after compression, and the projections increase to the identity, giving the formula in measure.

If $Y_{ij}$ and $Y_{ji}$ are nonzero then $R,S$ are nonzero. A bounded product $A p^{\pm1} C$ with nonzero affiliated factors in the other letters forces $A,C\in L^2$. With the same cutoffs on $A,C$, the squared trace norm of the product is the product of the two squared trace norms by freeness. In detail, for $E_m=1_{[0,m]}(|A^*|)$ and $F_m=1_{[0,m]}(|C|)$,
\[
 \|E_m A\|_2^2\|C F_m\|_2^2=\|E_m A p^{\pm1} C F_m\|_2^2
 \le\|A p^{\pm1} C\|^2 .
\]
Both factors increase to strictly positive limits, so each limit is finite. Thus $R,S$ in the first case and $Rd,dS$ in the second belong to $L^2$. They are bounded by the square summability argument of Section~III.2. The two expansions of $Z$ bound both entries, since in the second expansion a factor $d$ can be removed at either end. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p39:support}]\pf{support}
Suppose first that $b=n$ and $U,V$ are invertible. Then $Y$ is the affiliated inverse of the bounded matrix $U^{-1}G V^{-1}$. Put $Y$ in block triangular form by ordering its strongly connected components. Its diagonal blocks are bounded by Lemma~\ref{p39:cyclebound}. The inverse is triangular with inverse diagonal blocks, by elimination over the division ring. Since this inverse is bounded, triangular substitution expresses every block of $Y$ by sums and products of bounded blocks. Hence $G^{-1}$ is bounded.

In general, for $z\notin\spc(F)$ let $R_0=(zI-F)^{-1}$. The matrix
\[
                  I+Y\pi=(I-VR_0 U\pi)^{-1}
\]
is triangular in the same order with bounded diagonal blocks. The argument just given makes it bounded. Thus
\[
               G^{-1}=R_0+R_0 U\pi (I+Y\pi) V R_0
\]
is bounded as well.

An isolated spectral point carries positive Brown mass. Indeed the trace of its Riesz idempotent is positive by similarity to a nonzero projection. Dividing by $n$ gives the enclosed Brown mass by integrating the derivative of the logarithmic potential on a small circle in the resolvent set. Explicitly $2\partial_z\log\D G=\TT(G^{-1})$ there, and the contour integral divided by $2\pi i$ counts the mass with factor $n$. This removes the finite exceptional set in either open region under consideration and covers finite $\spc(F)$. The inclusion of Brown support in the spectrum follows from harmonicity on the resolvent set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p39:hausdorff}]\pf{hausdorff}
In the first case weak convergence in probability follows from Theorem~\ref{p37:brown}. In the second use Theorem~\ref{p37:feedback} with zero feedback, taking the inverse independent permutations as the new letters. The denominator is always invertible. The discarded space of constants is reducing and has dimension $n$.

For each fixed $z$ outside the limiting spectrum, strong convergence off constants \cite[Theorem 3]{bc} bounds the least singular value of $zI-X_N$ away from zero in probability. Indeed apply norm convergence to $I-(zI-X_N)^*(zI-X_N)/M$ for a sufficiently large $M$. The fixed matrix version of norm convergence follows by passing to an almost surely convergent subsequence on a countable dense polynomial algebra and using complete isometry of the resulting faithful representation in the quotient by norm-null sequences. The least singular value is 1-Lipschitz in $z$, and the spectra lie in a common bounded disk by the coefficient bound. A finite covering excludes all points at any fixed positive distance from the limiting spectrum. For the reverse inclusion take a finite net in the spectrum. Each open disk about each net point has positive Brown mass by Theorem~\ref{p39:support}, so weak convergence supplies eigenvalues in all these disks with probability tending to one.
\end{proof}

\section{Feedback through a bounded inverse}\label{p39:sec5}

\begin{corollary}\label{p39:regularfb}
Let $C$ be a square group polynomial matrix of size $b$ in the old letters, and suppose $\pi-C$ is invertible in the reduced group $C^*$-algebra. For
\[
                    X=F+U(\pi-C)^{-1} V
\]
all conclusions of Theorem~\ref{p39:support} hold. If $F$ satisfies a scalar polynomial identity and $I-C(1,\ldots,1)$ is invertible, the conclusion of Theorem~\ref{p39:hausdorff} holds as well, with any convention on the vanishing probability event of a singular denominator.
\end{corollary}
\begin{proof}\pf{regularfb}
Write $J=(\pi-C)^{-1}$. Use
\[
 G=\begin{pmatrix}zI-F& U\\ V&\pi-C\end{pmatrix},
       \qquad Y=(G^{-1})_{22}=J+JV(zI-X)^{-1}UJ .
\]
The potential $2\log\D G$ differs from that of the characteristic matrix by a constant. Delete the row and column of $p_j$ to obtain $B$, and denote the remaining parts of that column and row by $u,v$. The scalar Schur complement is $p_j-h$, where $h=C_{jj}+vB^{-1}u$. All these operations are over the division ring outside a finite exceptional set. In fact, for the remaining indices $H$, the matrix $\pi_H-C_{HH}$ is invertible in the affiliated algebra. Its log determinant is nonnegative by common rotation of the fresh letters and the circle mean formula applied to $\pi_H^{-1}C_{HH}$. Thus elimination at infinity is valid.

Lemma~\ref{p39:rowlog} now uses $p_j^{-1}$ instead of $p_j$. For Lemma~\ref{p39:curvature} adjoin a scalar block $1$ to $B$ and entries $1,C_{jj}$ to $u,v$ respectively. The proof works for every affine $B$, with $d'=-a v B^{-1} B' B^{-1} W^{-1}$. If $h$ is nonconstant, its first nonconstant term at infinity gives $h'\ne0$, so Proposition~\ref{p39:strict} applies. If it is constant, it equals
\[
           h_\infty=C_{jj}+C_{jH}(\pi_H-C_{HH})^{-1}C_{Hj}.
\]
But $(p_j-h_\infty)^{-1}=J_{jj}$ is bounded. For $h_\infty\ne0$, one is therefore outside the spectrum of the affiliated $R$-diagonal element $p_j^{-1}h_\infty$. Its Brown support is the annulus with inner radius $\|h_\infty^{-1}\|_2^{-1}$ and outer radius $\|h_\infty\|_2$ by \cite[Theorem 4.17 and Remark 4.18]{b37-hs}. Thus the same strict alternatives hold. The zero case is immediate.

Now $Y_{jj}=Z=(p_j-h)^{-1}$ is bounded. Changing the sign of $p_j$ again gives transitivity of the nonzero entries of $Y$. For $i\ne j$, block inversion gives $Y_{ii}=(B^{-1})_{ii}+RZS$, $Y_{ij}=RZ$, $Y_{ji}=ZS$, where $R,S$ are the corresponding row of $-B^{-1}u$ and column of $-vB^{-1}$. Extracting the Fourier coefficient as in Lemma~\ref{p39:cyclebound}, with the phase reversed, bounds every entry on a directed cycle.

For $z\notin\spc(F)$ the inverse $Y^{-1}=\pi-C-V(zI-F)^{-1}U$ is bounded, so triangular substitution bounds $Y$ and block inversion bounds $(zI-X)^{-1}$. In the square invertible case write
\[
                  G_0=U^{-1}(zI-F)V^{-1}.
\]
For generic $z$, $Y=J+J(G_0-J)^{-1}J$ and $Y^{-1}=\pi-C-G_0^{-1}$ over the division ring. Throughout the argument we may exclude finitely many more points to make the zero pattern of $Y$ and its inverse equal to the formal one. In the block order of $Y$, the entries below the block diagonal of $C+G_0^{-1}$ therefore vanish identically in $z$. Since $G_0^{-1}$ vanishes at infinity, $C$ and $G_0^{-1}$ are separately block triangular in this order. Hence so are $J,J^{-1}$ and $G_0$. The diagonal blocks of $(G_0-J)^{-1}=J^{-1}(Y-J)J^{-1}$ are bounded. Triangular substitution for the bounded operator $G_0-J$ gives boundedness of its full inverse and thus of $(zI-X)^{-1}$. Remove exceptional points as in Theorem~\ref{p39:support}.

In the permutation model, strong convergence off the constants gives a uniform bound on the denominator inverse there with probability tending to one. On the constants use $I-C(1,\ldots,1)$. Theorem~\ref{p37:feedback} gives the weak limit. Strong convergence extends to the inverse on the complement by polynomial approximation of the reciprocal on a common compact positive interval for the squared singular values. The finite covering in Theorem~\ref{p39:hausdorff} finishes the proof.
\end{proof}

\begin{research}\label{question-3}
When the factors $U,V$ are rectangular and the background $F$ is arbitrary, does the unperturbed eigenvalue law of $F(S)+U(S)\Pi V(S)$ converge in probability to the free Brown measure? The support theorem in Part~I would then give Hausdorff convergence off the constants.
\end{research}
\par\endgroup

\begingroup
\piece{IV}{Independent phases, finite quotients and spectral radii}{38}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p38:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p38:#1}, \hyperref[p38:proof:#1]{proof on p.~\pageref*{p38:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\TT}{\mathcal T}
\newcommand{\HH}{\mathcal H}
\newcommand{\bbF}{\mathbb F}
\newcommand{\B}{\mathcal B}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ga}{\Gamma}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\smin}{s_{\min}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\supp}{\operatorname{supp}}
\section{Determinants and eigenvalues}\label{p38:sec1}

Let $s=(s_1,\ldots,s_m)$ and $p_1,\ldots,p_b$ together form a free basis. Write $\pi=\diag(p_i)$ and take $K\in M_b(\C\bbF_m)$ in the letters $s$. We use the trace $\TT$ given by ordinary matrix trace and the group trace, so $\log\D(B)=\TT\log|B|$. The Brown measure of a matrix of size $b$ uses $\TT/b$.

In a finite right action on $N$ sites, replace each letter by the operator $x(v)\mapsto\omega_v x(vs_j)$, with one phase of modulus one for each arrow of that letter. Inverse letters use the inverse operators. Increasing girth means that for each nonidentity word eventually there are no fixed sites. Write $K_N,\Pi_N$ for the resulting matrices. Only the phases on the $p_i$ are required to be random, independently uniform on the unit circle.

For $u,v\in\R^b$ put $D_u=\diag(e^{u_i})$ and
\[
 H=D_{-u/2}K D_{-v/2},\qquad
 \Phi(u,v)=\sum_i(u_i+v_i)+\TT\log(I+H^*H).
\]

\begin{maintheorem}\label{p38:phase}
For every sequence of increasing girth, uniformly over all choices of phases on the $s_j$,
\[
          N^{-1}\log|\det(\Pi_N-K_N)|\ \longrightarrow\
                           \log\D(\pi-K)\qquad\text{in }L^2 .
\]
The logarithm is nonnegative in the free model and satisfies
\begin{equation}\label{p38:var}
 2\log\D(\pi-K)=
 \sup_{a\in\R^b}\left[
     \inf_{r\in\R^b}\Phi(r,a-r)-\sum_i\log(1+e^{a_i})\right].
\end{equation}
The same right side is the limit of $N^{-1}\log\E|\det(\Pi_N-K_N)|^2$.
\end{maintheorem}

The infimum permits only $b$ variables. A direct finite determinant expansion introduces $bN$ variables. The point is to compare the two infima even when the minimizing variables have no uniform bound. A weighted sum of their differences suffices. The limiting weights in the first variation have zero divergence at \emph{every} site of the finite action.

\begin{maintheorem}\label{p38:chain}
In any finitely generated free group there is a decreasing sequence of normal subgroups of finite index cofinal among all such subgroups with the following property. For every freely generating word tuple $(s,p)$ and every choice of the matrices below, the empirical eigenvalue measures in the regular representations of the successive quotients converge to the Brown measures of
\begin{align}
       &F(s)+U(s)\pi V(s), \label{p38:pol}\\
       &D(s)+A(s)(\pi-C(s))^{-1}B(s). \label{p38:rat}
\end{align}
All coefficients are matrices over $\C\bbF_m$. In \eqref{p38:pol} the matrices have size $b$ and $U,V$ are invertible over this ring. In \eqref{p38:rat} the matrices are conformable, $C$ has size $b$ and $D$ satisfies a nonzero polynomial over $\C$. Use the Moore--Penrose inverse on finite quotients and the affiliated inverse in the free model.
\end{maintheorem}

For example $F$ may include every word in two noncommuting letters up to any fixed degree with arbitrary matrix coefficients. The same tower works for all degrees and all choices of complex coefficients.

\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question}&\textbf{Result and proof}\\\midrule
What is the limit?&Theorem~\go{phase}. Lemma~\go{free} gives the upper bound.\\
Can the minimizing variables diverge?&Lemma~\go{stable} and Proposition~\go{flow} reduce the cost to a sum of edge differences.\\
Which quotients work together?&Theorem~\go{chain} applies even when a finite denominator is singular.\\
Spectral edges&Theorem~\go{radius} gives both edges under invertibility. Corollary~\go{annulus} gives Hausdorff convergence.\\
Do phases suffice in general?&Theorem~\go{failure} gives a transitive counterexample for every phase assignment. Corollary~\go{law} computes the law lost.\\
\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,thick]
\foreach \j in {1,2,3}{
 \node[draw=MidnightBlue,circle,fill=MidnightBlue!5] (x\j) at (0,3-\j) {$i_{\j}$};
 \node[draw=teal,circle,fill=teal!5] (y\j) at (3,3-\j) {$j_{\j}$};
 \node[draw=BrickRed,circle,fill=BrickRed!5] (z\j) at (6,3-\j) {$k_{\j}$};}
\foreach \j/\k in {1/3,2/1,3/2}{
 \draw[->,MidnightBlue] (x\j)--(y\k);
 \draw[->,teal] (y\j)--(z\j);}
\draw[->,BrickRed] (z1) to[out=140,in=40] (x1);
\draw[->,BrickRed] (z2) to[out=-100,in=-80,looseness=1.36] (x3);
\draw[->,BrickRed] (z3) to[out=-123,in=-70,looseness=1.12] (x2);
\end{tikzpicture}
\caption{A circulation of weight one around $i,j,k$ after lifting the three bijections. The type cycle need not close after three steps on a given site. Each site still has one incoming and one outgoing edge. The first variation uses the same balance with signed real weights.}\label{p38:cyclefig}
\end{figure}

\section{An upper bound on the free group}\label{p38:sec2}

For $t>0$ let
\[
 \Phi_t(u,v)=\log\D
   \begin{pmatrix}tI+D_u&iK\\ iK^*&tI+D_v\end{pmatrix}.
\]
The Schur complement is positive and $\Phi_0=\Phi$. Each $\Phi_t$, including $t=0$, is convex in $(u,v)$. Indeed, take regular finite quotients with increasing girth. The ordinary determinant is a sum of exponentials with nonnegative coefficients by expansion in minors, and its logarithm per site tends to $\Phi_t$ by the Schur formula and polynomial approximation to the logarithm on a compact positive interval. This approximation also works uniformly over all arrow phases, since a word that reduces to the identity has phase one and every other fixed word eventually has zero trace.

\begin{lemma}\label{p38:free}
The left side of \eqref{p38:var} is at most the right side.
\end{lemma}
\begin{proof}\pf{free}
Use the self-adjoint dilation of $\pi-K$ with upper right block $\pi-K$ and zero diagonal, denoted by $\HH$. Each coset $g\bbF_m$ supports one copy of the dilation of $-K$. Contracting these copies gives a tree joined by single $p_i$ arrows. A nonbacktracking cycle would be a reduced free product word in the first factor containing a letter from the second.

Cut one arrow of type $i$. Denote the diagonal values of $(tI+i\HH)^{-1}$ computed on the detached branches at its column and row endpoints by $x_i,y_i$ respectively. They are positive by the symmetry of the diagonal spectral measures and differentiable for $t>0$. Translation makes them independent of the site. Eliminating all branches at one copy adds $x_i$ to row diagonal $i$ and $y_i$ to column diagonal $i$ throughout the copy. The direct sum of the inverses has norm at most $1/t$, so the Schur complement is valid on the infinite space. Conjugating by a change of sign on the column space gives the matrix in $\Phi_t$ at $u_i=\log x_i$, $v_i=\log y_i$.

Restoring just one cut edge gives diagonal values $y_i/(1+x_i y_i)$ and $x_i/(1+x_i y_i)$ at its row and column. Hence the two partial derivatives with respect to $u_i,v_i$ are both $q_i=x_i y_i/(1+x_i y_i)$, by the trace derivative of the logarithmic determinant. It follows that
\[
 \TT\log(t^2I+(\pi-K)^*(\pi-K))=
             \Phi_t(u,v)-\sum_i\log(1+x_i y_i).
\]
In fact the terms involving $u',v'$ cancel. The remaining derivatives are the sum of the full diagonal resolvent entries at one site, and both sides are $2b\log t+o(1)$ at infinity.

Write $h(q)=-q\log q-(1-q)\log(1-q)$, continuously at the endpoints. Tangency bounds the last right hand side above, for \emph{every} $r,a$, by
\[
                \Phi_t(r,a-r)-q\cdot a-\sum_i h(q_i).
\]
Pass to a subsequence on which $q$ converges as $t\downarrow0$. Take the infimum in $r$ and choose $a_i$ with $\log(1+e^{a_i})-q_i a_i$ arbitrarily close to $h(q_i)$ for the limiting $q$. This gives the claim even if some branch values escape to infinity.
\end{proof}
\section{The cost of matching rows and columns}\label{p38:sec3}

Reorder the columns by the underlying permutation of $\Pi_N$, writing $M=K_N P^{-1}$ for that permutation matrix $P$. Then the absolute determinant in Theorem~\ref{p38:phase} is $|\det(\diag(\omega)-M)|$, with $bN$ independent phases. For vectors $u,v$ indexed by these $bN$ positions put
\[
 f(u,v)=\log\det\begin{pmatrix}D_u&iM\\iM^*&D_v\end{pmatrix},
 \qquad g(a)=\inf_r f(r,a-r).
\]
In particular $f=\sum(u_e+v_e)+\log\det(I+H^*H)$ with $H=D_{-u/2}M D_{-v/2}$. We use $e,f'$ for positions when the symbol $f$ denotes this function.

\begin{lemma}\label{p38:stable}
For any square complex $M$ and every $a$,
\[
 \log\E|\det(\diag(\omega)-M)|^2
            \ \ge\ g(a)-\sum_e\log(1+\exp a_e).
\]
\end{lemma}
\begin{proof}\pf{stable}
The exponential of $f$ is a polynomial in $X_e=e^{u_e},Y_e=e^{v_e}$. The coefficient of $X_I Y_J$ is $|\det M_{I^c,J^c}|^2$ when $|I|=|J|$, and zero otherwise. Reciprocate all $Y$ and multiply by $\prod Y_e$. The new polynomial is real stable. When all variables are in the upper half-plane, negating the lower block row gives a matrix with positive definite imaginary part, since the off-diagonal blocks are adjoints. Identify $X_e=Y_e$ and extract degree one for each pair. This preserves stability or gives zero, by differentiation and specialization. The final answer is the sum with $I=J$, which is the second moment by orthogonality of the phase monomials.

At one step a slice at positive values of the other variables has form $A+BX+CY+EXY$ with $AE\le BC$ by stability. For $0\le q\le1$,
\[
 \inf_{X,Y>0}\frac{A+BX+CY+EXY}{X^qY^{1-q}}
             \le e^{2h(q)} B^q C^{1-q}
             \le e^{h(q)}(B+C).
\]
Indeed optimizing the common scale leaves $BX+CY+2\sqrt{AEXY}$ in the numerator, bounded by $(\sqrt{BX}+\sqrt{CY})^2$. Now optimize the ratio and use weighted arithmetic and geometric means. Zero entries follow by limits or direct minimization. Iteration with exponents $q_e,1-q_e$ gives the lower bound
\[
       \inf_{u,v}\big(f(u,v)-q\cdot(u+v)\big)-\sum_e h(q_e)
\]
for the log second moment. The function $g$ is finite, convex by partial minimization, and has each coordinate slope in $[0,1]$ by the expansion of $f$. Use any subgradient $q$ at $a$. The infimum becomes $g(a)-q\cdot a$, proving the assertion.
\end{proof}

For a type vector $a\in\R^b$ write $\bar a$ for its replication at every site.
\begin{proposition}\label{p38:flow}
At fixed $a$, uniformly over all phases on the old generators,
\[
                 N^{-1}g(\bar a)\ \longrightarrow\
                           \inf_r\Phi(r,a-r).
\]
\end{proposition}

\begin{proof}\pf{flow}
Draw one directed edge $i\to j$ for each nonzero group coefficient $K_{ij,w}$. First assume strong connectivity. In $M$ each such edge lifts to a bijection between the sites of its two types. Distinct edges in one entry have disjoint lifts for large $N$ by increasing girth. Each lifted edge $e\to f'$ then has modulus $|K_{ij,w}|$.

We need a bound independent of the size of the entries of a minimizing vector $l$. For $u=l,v=\bar a-l$,
\[
     |H_{ef'}|^2=|K_{ij,w}|^2\exp(l_{f'}-l_e-a_j).
\]
Make two copies of the positions, for rows and columns. Partition the edges into a bounded number of induced matchings. Indeed, forbid a common colour on two edges that meet or have adjacent endpoints. The maximum number of forbidden neighbours is bounded in terms of the two degrees. For each induced matching $J$ the minor expansion gives
\[
        \log\det(I+H^*H)\ \ge\
                    \sum_{(e,f')\in J}\log(1+|H_{ef'}|^2).
\]
Every subset contributes its diagonal product. Summing shows that the sum of the positive parts of $l_{f'}-l_e$ over all lifted edges is at most a constant times $N+\log\det(I+H^*H)$.

Each type edge lies on a directed cycle. Add one such cycle per edge to obtain a strictly positive circulation. Its lifts are balanced at every position because the edges lift to bijections. The weighted sum of all differences therefore vanishes, so the same bound controls the negative parts. In particular
\begin{equation}\label{p38:tv}
       \sum_{e\to f'}|l_{f'}-l_e|=O(N)
      \qquad\text{if}\qquad f(l,\bar a-l)\le f(0,\bar a)+1 .
\end{equation}
Applying the estimate to replicated type vectors and passing to the limit gives coercivity of $\Phi(r,a-r)$ modulo constants, since the graph is connected. Fix a minimizer $r$.

At the replicated vector $\bar r$, the derivative in direction $d$ is
\[
        \sum_{e\to f'} c_{ef'}(d_{f'}-d_e),\qquad
 c_{ef'}=\Re\left(H_{ef'}[(I+H^*H)^{-1}H^*]_{f'e}\right).
\]
For each type edge these coefficients converge uniformly in the lifted edge and the prescribed phases to a single real value. To see this, approximate the inverse by a polynomial in $H^*H$ on a common norm interval. Each entry product then sums fixed closed paths beginning with the chosen edge. For large girth precisely the freely trivial words close, and all their phases cancel. The polynomial approximation error is uniform in operator norm.

The limiting values have zero divergence on types. Indeed the derivatives on replicated directions divided by $N$ converge to those of $\Phi(r,a-r)$, by the same polynomial approximation or by convexity and differentiability. These derivatives vanish at $r$. Thus the limiting coefficients lift to a signed circulation on the finite graph. Their contribution to the first variation is zero for \emph{every} direction.

Take $l$ within one of the infimum. Apply convexity at $\bar r$ with direction $d=l-\bar r$. Write $c^\infty$ for the lifted limiting circulation. Since the divergence vanishes at each site, \eqref{p38:tv} gives
\[
 \left|\sum_{e\to f'}c_{ef'}(d_{f'}-d_e)\right|
 \le \|c-c^\infty\|_\infty
       \sum_{e\to f'}|d_{f'}-d_e|=o(1)O(N).
\] This proves the lower bound. Testing at $\bar r$ gives the other bound.

For several strongly connected components both infima split as sums. In the finite minor expansion keep all choices with equal row and column counts in each diagonal block. The corresponding minors are triangular by blocks and give the product of the diagonal contributions. For the reverse bound add constants to $l$ on the blocks decreasing along all arrows between distinct blocks. Sending the gaps to infinity kills the off-diagonal blocks. The same lower bound for $\Phi$ follows by finite approximation at fixed type vectors, and the same scaling works in operator norm. A singleton without a loop contributes just $a_i$.
\end{proof}
\begin{lemma}\label{p38:mart}
Let $Y=\log|f(\omega)|$ for a nonzero multiaffine polynomial of $m$ independent uniform circle variables. With $\mathcal F_j=\sigma(\omega_1,\ldots,\omega_j)$ and
$D_j=\E[Y\mid\mathcal F_j]-\E[Y\mid\mathcal F_{j-1}]$,
\[
 D_j\le\log2,\qquad
 \E[D_j^2\mid\mathcal F_{j-1}]\le\pi^2/12,\qquad
 \Pr\{Y-\E Y>t\}\le e^{-c\min(t^2/m,t)}\quad(t>0)
\]
for an absolute $c>0$. For $1\le p<\infty$ one has
$\|Y-\E Y\|_p\le C_p m$.
\end{lemma}
\begin{proof}\pf{mart}
For fixed other variables write $f=a+b\omega_j$. Nonzero polynomials have null zero sets on the torus by induction and Fubini. The circle mean is
$\log\max(|a|,|b|)$. Iteration bounds $\E Y$ below by the logarithm of the modulus of any nonzero coefficient. Since $Y^+$ is bounded, $Y$ is integrable.
After subtracting the circle mean, a rotation and possibly reflection give
\[
 g_\rho(\theta)=\log|1-\rho e^{i\theta}|
 =-\sum_{k\ge1}\rho^k\frac{\cos k\theta}{k},\qquad
 \rho=\frac{\min(|a|,|b|)}{\max(|a|,|b|)} .
\]
The series converges in $L^2$ even at $\rho=1$ by taking radial limits.
For $\rho\ge1/2$, $|1-\rho e^{i\theta}|^2\ge 2\sin^2(\theta/2)$.
Therefore
\[
 \sup_{\rho\in[0,1]}\|g_\rho\|_p<\infty,\quad g_\rho\le\log2,\quad
 \|g_\rho\|_2^2=\tfrac12\sum_{k\ge1}\rho^{2k}/k^2\le\pi^2/12.
\]
$D_j$ averages the centred slice over all later variables. Conditional Jensen
gives the first two bounds and $\|D_j\|_p\le C_p$.
For $0\le\lambda\le1$ the inequality
$e^{\lambda x}\le1+\lambda x+2\lambda^2 x^2$ for $x\le\log2$ gives
\[
 \E[e^{\lambda D_j}\mid\mathcal F_{j-1}]\le e^{\pi^2\lambda^2/6},
 \qquad
 \Pr\{Y-\E Y>t\}\le
 \inf_{0\le\lambda\le1} e^{-\lambda t+m\pi^2\lambda^2/6}.
\]
Take $\lambda=\min(1,3t/(m\pi^2))$ and sum the $L^p$ bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p38:phase}]\pf{phase}
Lemma~\ref{p38:stable} and Proposition~\ref{p38:flow} bound the lower limit of the log second moment per site below by the right hand side of \eqref{p38:var}. For the upper bound, truncate the logarithm of the singular values below. Increasing girth and polynomial approximation give
\[
 \limsup_N\ \sup_{\text{all phases}}\ N^{-1}\log|\det(\Pi_N-K_N)|
                            \le \log\D(\pi-K).
\]
The second moment is at least one by the full phase monomial. Lemma~\ref{p38:free} now gives equality of the limits in the second moment assertion and \eqref{p38:var}.

Write $Y=\log|\det(\Pi_N-K_N)|$, $L=\log\D(\pi-K)$.
The full monomial is nonzero. Lemma~\ref{p38:mart} with $m=bN$ gives
$\operatorname{Var}Y\le bN\pi^2/12$. If $\E Y/N\le L-2\epsilon$ on a subsequence, then
\[
 \E e^{2Y}\le e^{2N(L-\epsilon)}
          +e^{2N(L+o(1))}\Pr\{Y-\E Y>\epsilon N\}
 \le e^{2N(L-\epsilon)}+e^{N(2L-c_{\epsilon,b}+o(1))}.
\]
This contradicts $N^{-1}\log\E e^{2Y}\to2L$. The uniform upper bound
gives $\limsup\E Y/N\le L$, so $\E|Y/N-L|^2\to0$.
\end{proof}

\begin{corollary}\label{p38:continuity}
For fixed finite word sets the function $K\mapsto\log\D(\pi-K)$ is continuous on the entire coefficient space, including changes of support.
\end{corollary}
\begin{proof}\pf{continuity}
Upper semicontinuity follows by truncation. For fixed $a$ in \eqref{p38:var} take near minimizers $r_n$ with errors tending to zero for $K_n\to K$. The values of $\TT\log(I+H_n^*H_n)$ are bounded by testing at zero. Hence every scaled coefficient is bounded. Indeed, for a single type edge its lifts form a matching which splits into boundedly many induced matchings. The estimate in Proposition~\ref{p38:flow}, taken to the free limit separately for each $n$, bounds the logarithm of one plus the squared modulus of this coefficient.

Pass along a subsequence realizing the lower limit with all scaled coefficients convergent. Inside each strongly connected component of the limiting support, $r_{n,j}-r_{n,i}$ stays bounded on every edge since the original coefficient there stays away from zero and there is a return path. Take limits of these differences. Any directed cycle of nonzero limiting scaled coefficients uses only edges already nonzero in $K$, since the scaling differences telescope around the cycle. Thus the limiting scaled matrix has the old diagonal blocks with finite scalings and possibly additional arrows between them in an acyclic order. The block lower bound from Proposition~\ref{p38:flow} applies. Continuity of the regularized logarithm gives lower semicontinuity of the infimum at fixed $a$. Take the supremum.
\end{proof}

\section{A common sequence of finite quotients}\label{p38:sec4}

\begin{proof}[Proof of Theorem~\ref{p38:chain}]\pf{chain}
First take any actions of increasing girth on the displayed letters and attach independent circle phases. In \eqref{p38:pol} factor the characteristic matrix, up to sign, as
\[
                  U(\pi-K_z)V,\qquad K_z=U^{-1}(zI-F)V^{-1}.
\]
The logarithms for $U,V$ converge by uniform bounds on both the matrices and their inverses. Theorem~\ref{p38:phase} treats the middle factor at each $z$.

For \eqref{p38:rat} use the polynomial in $z$ obtained by taking the determinant of the finite version of
\[
     \begin{pmatrix}zI-D&A\\ B&\pi-C\end{pmatrix}.
\]
Off the finite root set of the annihilating polynomial, $(zI-D)^{-1}$ is a polynomial in $D$ by division. Elimination leaves $\pi-C-B(zI-D)^{-1}A$, so the same argument gives convergence of the normalized logarithm. The finite denominator is invertible almost surely by its full phase monomial. The free denominator has determinant at least one, so its affiliated inverse has integrable positive logarithm. Elimination in the other order, using multiplicativity for affiliated operators \cite[Propositions 2.5 and 2.6]{b37-hs}, gives the log determinant of the characteristic matrix plus the constant $\log\D(\pi-C)$.

In each case the logarithms per site converge in probability for almost every $z$ to a constant plus $d$ times the Brown potential, where $d$ is the output size \cite[Theorem 2.7]{b37-hs}. They are locally uniformly bounded above by the block norm bounds. Let $u_N$ denote the logarithm per site of the polynomial determinant,
$b_N$ that of its leading coefficient, and $\xi_j$ its roots with multiplicity.
Thus $b_N=0$ in \eqref{p38:pol} and $b_N=N^{-1}\log|\det(\Pi_N-C_N)|$ in \eqref{p38:rat}.
Theorem~\ref{p38:phase} bounds $\|b_N\|_2$ uniformly. On $B_R=\{|z|\le R\}$,
\begin{align*}
 u_N^-&\le b_N^-+N^{-1}\sum_{j=1}^{dN}\log^-|z-\xi_j|,\\
 \int_{B_R}(\log^-|z-\xi|)^2\,dA(z)
 &\le 2\pi\int_0^1r\log^2 r\,dr=\pi/2,\\
 \|u_N^-\|_{L^2(d\Pr\,dA)}
 &\le |B_R|^{1/2}\|b_N\|_2+d\sqrt{\pi/2}.
\end{align*}
Integration of the probabilities of deviations gives convergence in product
measure. The bounds on both parts give uniform integrability, hence $L^1$
convergence there. Against $\varphi\in C_c^\infty(B_R)$ we obtain
\[
 \frac{1}{dN}\sum_j\varphi(\xi_j)=\frac{1}{2\pi d}
             \int u_N\,\Delta\varphi\,dA\longrightarrow \int\varphi\,d\mu
 \quad\text{in }L^1(d\Pr),
\]
where $\mu$ is the Brown law. Since $\mu(\C)=1$, the expected laws converge weakly.

Write $G$ for the subgroup generated by the tuple in the ambient free group $F_0$. In the based Schreier graph for $G$ take the finite union of the word loops of the tuple. Its fundamental group maps isomorphically onto $G$. Complete the partial permutation in each colour on these vertices to a permutation. This gives a finite cover defining a subgroup $J$ of finite index with $G$ a free factor, by extending a spanning tree.

Take $Q=F_0/R$ finite with $R$ normal and contained in the core of $J$. Attach independent phases on the original generator arrows of $Q$. On the cover of the graph for $J$, conjugate by diagonal phases to set the lifts of a spanning tree equal to one, leaving the base fibre fixed. Conditional on the tree phases the remaining phases are independent uniform. They are precisely the arrow phases of a free basis of $J$ on $J/R$. Changing to a basis extending the tuple is an automorphism of this phase torus, because word substitution and its inverse cancel backtracking. Hence on the orbit of the identity the tuple has independent phases. Left translation gives the same law on every orbit. Expectation needs no independence between orbits. As the $R$ become cofinal, these actions have increasing girth on the tuple.

For original generators $a_j$ of $F_0$, of rank $k$, form the finite image under
\[
 a_j\mapsto(\delta_{(1,j)},\bar a_j)\quad\text{in}\quad
           (\Z/M\Z)^{Q\times\{1,\ldots,k\}}\rtimes Q
\]
with the left translation action. Right translation on the whole group is a direct sum of regular representations of the image. Fourier transformation on the abelian factor gives exactly the uniform grid average over independent $M$th roots of unity on all arrows of $Q$, since the added coordinate at $x$ is $(x,j)$. The finite inverse convention respects this decomposition.

At fixed $Q$ grid averages converge to circle averages uniformly on closed coefficient balls of fixed degrees and sizes. Indeed along any failing sequence take convergent coefficients and round a continuous phase vector to the grids. Almost surely the limiting denominator is invertible on every orbit. Both evaluations then have converging eigenvalue measures by continuity of polynomial roots, and bounded convergence in the bounded Lipschitz metric gives a contradiction. This argument at fixed $Q$ needs no identities on $D,U,V$.

Enumerate tuples, sizes, degrees and integral ball radii, and enumerate all finite quotient kernels. At stage $n$ intersect the previous kernel with the next quotient kernel and the covering cores for the first $n$ tests. Form $Q$ from this intersection. Choose $M$ large enough that the first $n$ grid errors are below $1/n$. The resulting kernels decrease and are cofinal, and each fixed choice of coefficients has the desired limit.
\end{proof}
\section{The two spectral radii}\label{p38:sec5}

Write $W(K)_{ij}=\tau(K_{ij}^*K_{ij})=\sum_w|K_{ij,w}|^2$, and $\rho$ for spectral radius. In the permutation model restrict to the orthogonal complement of the constants in every coordinate. The excluded space has dimension $b$ and may contribute outliers.

\begin{maintheorem}\label{p38:radius}
For $T=\pi K$,
\[
    \max\{|z|:z\in\operatorname{supp}\mu_T\}
           =\rho(T)=\sqrt{\rho(W(K))}.
\]
The largest eigenvalue modulus on the indicated complement for independent uniform permutations converges in probability to this number. If $K$ is invertible over the reduced group $C^*$-algebra, the least modulus converges to $1/\sqrt{\rho(W(K^{-1}))}$, the common inner radius of the free spectrum and the Brown support.
\end{maintheorem}
\begin{proof}\pf{radius}
Write $R=\rho(W(K))$. A word in $T^n$ records its successive private letters and the intervening old words, even when an old word is empty. Thus
\[
               \TT((T^n)^*T^n)={\bf1}^t W(K)^n{\bf1},
\]
and the word length is $O(n)$, so operator norm differs from the square root of this expression by at most a polynomial factor. Indeed convolution by a function on words of length $l$ has norm at most $(l+1)$ times its $\ell^2$ norm. For input words of length $k$ group the products by the number $j$ of cancellations. At an output $ab$ with $|a|=l-j$, $|b|=k-j$, use Cauchy--Schwarz on the sum of $f(ac)g(c^{-1}b)$ over $|c|=j$ with reduced concatenations. Summing the squared bound over $a,b$ costs at most $\|f\|_2^2\|g\|_2^2$ by uniqueness of the splits. For fixed $j$ different $k$ give orthogonal outputs. Sum over $j$, lengths and the fixed matrix entries. The spectral radius formula gives $\rho(T)=\sqrt R$.

The Brown law is radial by common rotation of the $p_i$ and is supported in the spectrum. For $0<r^2<R$ we prove $\log\D(rI-T)>b\log r$. It suffices to use one irreducible diagonal component of $W(K)$ attaining $R$, by triangularity and nonnegativity in Theorem~\ref{p38:phase}. On this component let $l,h>0$ be left and right Perron vectors, normalized by $\sum l_i h_i=1$. In \eqref{p38:var} for $K/r$ set $\exp(-a_i)=\epsilon l_i h_i$. Write $d$ for the minimizing vector and $H=D_{-d/2}(K/r)D_{(d-a)/2}$. Then
\[
  \TT(H^*H)=\frac{\epsilon}{r^2}\sum_{ij}
                 W(K)_{ij}l_jh_j e^{d_j-d_i}
             \ \ge\ \epsilon R/r^2 .
\]
The sum is convex with a stationary point at $d_i=-\log l_i$, since the weights $l_i W(K)_{ij}h_j$ are balanced. For a constant $C$ depending only on the finite supports, $\|H\|^2\le C\TT(H^*H)$ by Cauchy--Schwarz. The chord bound on the logarithm gives
\[
     \TT\log(I+H^*H)\ge C^{-1}\log(1+C\epsilon R/r^2).
\]
The cost in \eqref{p38:var} after cancellation is $\sum_i\log(1+\epsilon l_i h_i)\le\epsilon$. Small $\epsilon$ proves strictness. The circle mean formula for a radial potential now forces mass beyond $r$. This proves the support claim, including $R=0$ by the upper bound.

The permutation law converges by Theorem~\ref{p37:feedback} with zero direct term and zero feedback, using the inverse private letters. Removing the constants preserves this limit, so the lower bound follows from positive mass. For the upper bound, Bordenave and Collins \cite[Theorem 3]{bc} give convergence in probability of the norms of every fixed power on the complement. The matrix version also follows by applying complete isometry of an injective $*$-homomorphism to the scalar norm limit in the quotient of bounded sequences by norm-null sequences, after subsequence extraction. Use the bound by the $n$th root of the power norm and then increase $n$.
Finally $T^{-1}=K^{-1}\pi^{-1}$ is unitarily conjugate to $\pi^{-1}K^{-1}$. Put $J=K^{-1}$ in the reduced group algebra. We give the details allowing $J$ to have infinite support. The identity for the squared trace norm of each power passes by polynomial approximation. For the operator norm estimate approximate $J$ by group polynomials of degree $O(n^2)$ with error $O(e^{-c n^2})$ by truncating
\[
                       M^{-1}\sum_{j\ge0}(I-K^*K/M)^j K^*
\]
at $n^2$, with $M>\|K\|^2$. The error after taking the $n$th power of the product with $\pi^{-1}$ still decays faster than any exponential. Its approximant has degree $O(n^3)$, so the same polynomial factor in the norm comparison suffices.

For the Brown lower bound approximate $J$ entrywise in norm by group polynomials, keeping zero entries zero. In the chord bound the constant $C$ can be the sum of the squared ratios of operator norm to trace $L^2$ norm of the nonzero entries. These ratios remain bounded. On a fixed irreducible component the Perron eigenvalues converge, so the strict lower bound at a fixed interior radius is uniform by choosing a common small $\epsilon$. Upper semicontinuity of the log determinant in operator norm passes this lower bound to $J$. This determines the outer Brown radius for the inverse. Inversion of the Brown law gives the inner radius for $T$.

In the finite model strong convergence applied to $I-K^*K/M$ puts its norm off constants strictly below one with high probability. The same series gives norm convergence for each fixed power of the inverse product. This yields the inner exclusion. Brown convergence for the original model supplies eigenvalues arbitrarily close to the inner radius with high probability.
\end{proof}

\subsection*{Rational entries and square summability}
Write $x=C T^{-1}D$ with polynomial matrices and $T$ invertible in the affiliated
algebra. Such a representation follows by using block sums, upper triangular
products with off-diagonal $-D_1 C_2$, and the top left inverse block of
$\left(\begin{smallmatrix}0&C\\-D&T\end{smallmatrix}\right)$ for inversion.
The division closure of the complex free group ring is a division ring \cite{lin}. A rank factorization
$EF$ over it gives $(EF)^\dagger=F^*(FF^*)^{-1}(E^*E)^{-1}E^*$ for positive rank.
The singular distribution of $T$ has a gap or a positive power bound at zero
by the algebraic trace theorem for $T^*T$ \cite[\S3]{b37-sau} and Puiseux expansion of
its Stieltjes density. Thus $T^{-1}$ and $x$ have integrable positive logarithm.
The argument applies to the inverse of any invertible rational entry.

Suppose $x\in L^2$. On the left Cayley tree let $P$ cut the cone of words ending
in a fixed letter. The commutator with any polynomial matrix has finite rank,
since a bounded propagation path crossing the cut must start near its edge.
For $f$ in the dense domain of $T^{-1}D$ put $y=T^{-1}Df$. Then
\[
 TPy-DPf=[T,P]y+[P,D]f .
\]
If this residual is zero then $Pf$ belongs to that domain and $CPy=xPf$.
Thus $CPy-xPf$ factors through a fixed finite dimensional residual space
on the subdomain where both $f,Pf$ are admissible. To pass to all matrix
entries use the bounded regularization $x_\epsilon=(I+\epsilon xx^*)^{-1}x$:
\[
 x_\epsilon=(C,0)
 \begin{pmatrix}T&\epsilon DD^*\\-C^*C&T^*\end{pmatrix}^{-1}
 \binom D0 .
\]
The formula follows by elimination. For these bounded outputs the difference
factors through the residual on the whole dense domain, because $x_\epsilon Pf$
is always defined. Adding $[P,C]y$ in the corresponding enlarged system proves a
uniform commutator rank bound. Now $x_\epsilon\to x$ in $L^2$.

Let $c_w$ be the Fourier coefficients extended by zero on forbidden strings.
For nonempty $v,w$ with reduced concatenation, the entry from $w^{-1}$ to $v$
is $c_{vw}$. The two sites lie across the cone cut for the last letter of $v$.
Partition by this letter and the first letter of $w$ and take limits of minors.
Thus $(c_{vw})_{v,w}$ has finite rank, including the empty row and column.
Appending letters acts linearly on the row span, giving $c_w=\xi A_w\eta$ for
finite matrices. Consequently
\[
 \sum_w|c_w|^2 z^{|w|}=(\xi\otimes\bar\xi)
 (I-z\sum_a A_a\otimes\bar A_a)^{-1}(\eta\otimes\bar\eta).
\]
The series is bounded in the unit disk by $\|x\|_2^2$, so rationality gives
exponential decay of the squared shell sums. The length inequality
$\|\sum_{|w|=n}c_w w\|\le(n+1)(\sum_{|w|=n}|c_w|^2)^{1/2}$
follows by grouping convolution by the number of cancelled letters and
applying Cauchy--Schwarz to the common string at each split.
Thus the Fourier truncations converge exponentially in operator norm.

\begin{corollary}\label{p38:annulus}
For a nonzero scalar group polynomial $f$, put $r_+=\|f\|_2$ and $r_-=(\tau(|f|^{-2}))^{-1/2}$, interpreted as zero for an infinite integral. The inner radius is positive precisely for $f$ invertible in the reduced group algebra. The Brown support and the spectrum of $p f$ form the entire closed annulus $r_-\le |z|\le r_+$. The spectra in the independent permutation model off constants converge to this annulus in Hausdorff distance in probability.
\end{corollary}
\begin{proof}\pf{annulus}
The scalar case of \eqref{p38:var} gives
\[
       2\log\D(r-pf)=\max_{0\le s\le1}
                    \tau\log((1-s)r^2+s|f|^2).
\]
For nonconstant $|f|$, strict concavity and the endpoint derivatives put the maximizer in the interior precisely between the two radii. There the radial distribution function is $1-s$ by differentiating in $\log r$ and using the stationary equation. The maximizing $s$ decreases strictly with $r^2$, since the derivative in $s$ has derivative $-\tau(|f|^2((1-s)r^2+s|f|^2)^{-2})<0$ in $r^2$. Inside the lower radius and outside the upper radius the maximizing endpoints give masses zero and one. Constant modulus gives the uniform circle law directly.

Positive mass in every relative neighbourhood and a finite covering give Hausdorff approximation from within the support. The outer exclusion follows from Theorem~\ref{p38:radius}. When $r_->0$, the affiliated inverse is square integrable, hence bounded and in the reduced group algebra by the preceding square summability argument. This proves the invertibility criterion, since the inverse of an invertible element has finite trace norm of order two. The same radius theorem gives the inner exclusion, both in the free algebra and off constants, since $W(f^{-1})=\tau(|f|^{-2})$ by traciality. The Brown support is contained in the spectrum, so the two free radius bounds and the support calculation give equality.
\end{proof}

\section{A transitive approximation on which phases fail}\label{p38:sec6}

Convergence of fixed point \emph{fractions} to zero for nonidentity words is the usual free moment approximation.

\begin{maintheorem}\label{p38:failure}
In the free group on $v,a,b$ put $h=aba^{-1}b^{-1}$ and $T=v(1-h)$. There is a sequence of transitive finite actions converging in fixed point fractions to the free action for which $T_N$ is nilpotent for every assignment of arrow phases. Yet
\[
               \log\D(T)=0,\qquad \log\D(zI-T)\ge0
                             \quad\text{for all }z\in\C .
\]
In particular, for every $0<|z|<\sqrt2$ the normalized finite logarithm is $\log|z|$ and even the second moment has the wrong exponential rate.
\end{maintheorem}
\begin{proof}\pf{failure}
Use $L$ cyclically ordered layers of $n$ sites. The letter $v$ maps each layer bijectively to the next. The letters $a,b$ preserve layers and are the identity in layer zero. For arbitrary phases their restrictions on layer zero are diagonal and commute. Thus $1-h$ vanishes there. Each product of $L$ successive factors $v(1-h)$ passes through the zero layer, so $T_N^L=0$.

Choose all unspecified bijections independently uniformly. A reduced word of length $k$ started farther than $k$ layers from zero encounters a previously visited site with probability at most $k(k+1)/(n-k)$ for $n>k$. Indeed until the first repeat the next arrow is unexposed in the required direction, since immediate reversal is forbidden. The expected fraction of fixed sites is at most this bound plus $(2k+1)/L$. On layer one the probability that $a,b$ fail to act transitively is at most $\sum_{j=1}^{\lfloor n/2\rfloor}\binom nj^{-1}$ by counting invariant subsets. Transitivity there gives transitivity everywhere using $v$. Diagonal selection as $n,L\to\infty$ proves existence.

The nontrivial word $h$ is Haar, so $\log\D(1-h)=0$ by the circle integral, and $v$ is unitary. Rotating $v$ preserves the trace and rotates $T$. Hence its Brown measure is radial and the potential at $z$ is the integral of $\log\max(|z|,|\xi|)$ against it. This dominates the value at zero. In fact Theorem~\ref{p38:radius} gives outer Brown radius $\sqrt2$, so the integral strictly exceeds $\log|z|$ at every smaller positive radius. Nilpotence gives the finite formulas.
\end{proof}

\begin{corollary}\label{p38:law}
For $T$ of Theorem~\ref{p38:failure} the independent uniform permutation model, the normal tower in Theorem~\ref{p38:chain} and the model of increasing girth with uniform phases on $v$ all give the Brown law with area density
\[
             \frac{4\,\mathbf 1_{\{|z|<\sqrt2\}}}{\pi(4-|z|^2)^2}.
\]
Convergence in the random models is weak in probability. The same transitive actions of Theorem~\ref{p38:failure} give only the mass at zero for every $v f(a,b)$ with $f$ in the kernel of abelianization of the complex group ring. For each nonzero such $f$ the three positive conclusions hold with the corresponding Brown law, and the shifted logarithmic comparison fails on $0<|z|<\|f\|_2$.
\end{corollary}
\begin{proof}\pf{law}
All such $f$ vanish in layer zero because the two diagonal matrices there commute. Rotation and Theorem~\ref{p38:radius} give strict inequality over $\log|z|$ inside the outer radius. Use \eqref{p38:rat} and Theorem~\ref{p37:feedback} with $C=D=0$, $A=1$, $B=f$ and the private letter inverted. In the phased setting apply Theorem~\ref{p38:phase} to $v^{-1}-f/z$ and use the potential argument of Theorem~\ref{p38:chain}. Thus the assertions apply even when the factors on the right of the private generator have kernels in finite samples.

For $f=1-h$ the infimum in \eqref{p38:var} has no effect in size one. For $r=|z|>0$ it gives
\[
 2\log\D(zI-T)
      =\max_{0\le s\le1}\int_0^1
            \log\big((1-s)r^2+s|1-e^{2\pi i x}|^2\big)\,dx .
\]
Writing $a=(1-s)r^2+2s$, the integral equals $\log((a+\sqrt{a^2-4s^2})/2)$ by factoring the quadratic on the circle. The maximum occurs at $s=2(2-r^2)/(4-r^2)$ for $r^2<2$ and at zero for $r^2\ge2$, by differentiation and concavity. The potential is $\frac12\log(4/(4-r^2))$ in the inner disk and $\log r$ outside. Multiplying its radial derivative by $r$ gives the mass $r^2/(4-r^2)$ up to radius $\sqrt2$ and one thereafter. There is no atom at either boundary.
\end{proof}

\begin{research}\label{question-4}
For which transitive finite actions approaching the free action can unit phases on the generator arrows be chosen to recover the logarithmic determinants of every matrix in a given finite list with positive free determinant? Can this be characterized by the labelled cycles of the actions?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}